\documentclass[11pt,letterpaper,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,textwidth=6.50in,textheight=9.26in,centering,
            headheight=15pt,headsep=15pt,footskip=26pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem,needspace,titlesec}
\definecolor{deep}{HTML}{183A4D}
\definecolor{link}{HTML}{185B63}
\newcommand{\papertitle}{Irreducible Lattices in the Bidisk are not Automatic.}
\newcommand{\paperauthor}{Daniel T. Wise}
\title{\papertitle}
\author{\paperauthor}
\date{}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
   bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
   pdftitle={\papertitle},pdfauthor={\paperauthor}]{hyperref}
\newif\ifcombined
\combinedtrue
\ifdefined\ShortOnly\combinedfalse
  \hypersetup{pdftitle={Nonbiautomaticity of irreducible uniform bidisk lattices}}\fi
\ifdefined\LongOnly\combinedfalse
  \hypersetup{pdftitle={Nonautomaticity of irreducible uniform bidisk lattices}}\fi
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\titleformat{\chapter}[display]
  {\normalfont\color{deep}}{\large\scshape Chapter \thechapter}{6pt}{\LARGE\bfseries}
\titlespacing*{\chapter}{0pt}{0pt}{13pt}
\titleformat{\section}{\large\bfseries\color{deep}}{\thesection}{.7em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .5ex minus .4ex}{1.1ex}
\setlist[enumerate]{leftmargin=1.9em,label=\textup{(\arabic*)},itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\G}{\Gamma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\PSL}{\mathrm{PSL}_2(\R)}
\newcommand{\W}{\mathcal W}
\newcommand{\TT}{\mathbb T}
\newcommand{\LL}{\mathcal L}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\dg}{d_\G}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\ii}{\mathcal I}
\newcommand{\jj}{\mathcal J}

\newcommand{\ass}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\lead}[1]{\par\medskip\noindent{\color{deep}\bfseries #1.}\enspace}
\newcommand{\chaprefs}[1]{\par\medskip\needspace{3.5\baselineskip}%
  \phantomsection\pdfbookmark[1]{References}{#1}%
  \noindent{\bfseries\color{deep}References}\par\smallskip}
\makeatletter
\renewenvironment{thebibliography}[1]
 {\small\list{\@biblabel{\@arabic\c@enumiv}}%
    {\settowidth\labelwidth{\@biblabel{#1}}\leftmargin\labelwidth
     \advance\leftmargin\labelsep\usecounter{enumiv}\setlength{\itemsep}{3pt}%
     \setlength{\parsep}{0pt}\setlength{\topsep}{1pt}%
     \let\p@enumiv\@empty\renewcommand{\theenumiv}{\@arabic\c@enumiv}}%
   \sloppy\clubpenalty4000\widowpenalty4000}
 {\endlist}
\makeatother
\newcommand{\guide}[2]{\par\noindent\hyperref[#1]{\makebox[2.45em][l]{\ref*{#1}}#2}\nobreak
  \leaders\hbox to .54em{\hss{\color{deep!40}.}\hss}\hfill\nobreak
  \makebox[1.8em][r]{\pageref{#1}}\par}
\newcommand{\paperbyline}{%
  \begingroup
  \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
  {\centering\large\paperauthor\footnote{91\% ChatGPT 6.3, 6\% Claude, 3\% Neanderthal.}\par}%
  \endgroup
  \setcounter{footnote}{0}}
\begin{document}

\ifcombined
\thispagestyle{plain}
\pdfbookmark[0]{Introduction}{intro}
{\centering\fontsize{15.5}{18.5}\selectfont\bfseries\color{deep}\papertitle\par}
\vspace{4pt}
\paperbyline
\medskip
{\small\leftskip=1.8em\rightskip=1.8em
\noindent\textbf{Abstract.}
We prove Thurston's conjecture that irreducible uniform bidisk
lattices are not automatic. A counting estimate for returns to an
automaton state underlies both arguments. The direct proof of
nonbiautomaticity studies excursions along a segment. The proof of
nonautomaticity compares reading times using both ends of a path.\par}
\medskip
\noindent
A product of two closed hyperbolic surface groups acts properly and
cocompactly on the bidisk $\HH^2\times\HH^2$.
Reading shortlex geodesics in the two factors successively gives a
biautomatic structure. Multiplication on either side by a generator
in one factor moves the switch by at most one step, so two-sided
fellow travelling in the factors suffices. What if we change the lattice?

\medskip
\noindent\textbf{\color{deep}Main theorem.}
\emph{Let $\G$ be a uniform lattice in
$G=\PSL\times\PSL$ with dense projections to both factors.
Then $\G$ is not automatic. In particular, $\G$ is not biautomatic.}

\medskip
\noindent
Uniform means cocompact, and density of both projections is
irreducibility. We allow torsion and use synchronous automaticity
and biautomaticity throughout.

The nonuniform case is known. Since $G$ has real rank two, its
irreducible nonuniform lattices have exponential Dehn function
by Leuzinger and Pittet \cite[Thm.~1.1]{LP}. Automatic groups have
at most quadratic Dehn function \cite[Prop.~2.1]{Rees}.

\lead{Thurston's conjecture}
In the notes for his 1989 AMS Colloquium Lectures, Thurston
stated Conjecture~11.19 \cite[p.~50]{Thu}.

\begin{quote}
\itshape
A cocompact group of isometries of $\HH^2\times\HH^2$ which is not an
almost product of surface groups is not automatic.
\end{quote}

\noindent
As Thurston observed in the next paragraph, an irreducible uniform
lattice and a product of surface groups are quasi-isometric, since both
act geometrically on the same space. Thus \emph{automaticity is not a
quasi-isometry invariant}, even among fundamental groups of closed
nonpositively curved manifolds with isometric universal covers.
For explicit torsion-free irreducible examples take the fundamental
groups of the fake quadrics in D\v{z}ambi\'c
\cite[\S3.3.2 of the preprint]{Dz}. McCammond records the lattice
question just before Problem~34 in \cite[p.~13]{McC}.

\lead{The full isometry group}
We may read ``almost product'' as ``virtually a direct product''.

\smallskip
\noindent\textbf{Corollary.}
\emph{A discrete cocompact group of isometries of the bidisk is
automatic if and only if it is virtually a direct product of two
closed hyperbolic surface groups.}

\smallskip
\noindent
Intersect with the finite-index subgroup $G$ preserving the factors and
their orientations. By \cite[Def.~4.3.1 and Prop.~4.3.3]{Morris}, the
intersection either has dense projections or virtually splits as a product
of two Fuchsian groups. In the latter case both factors are cocompact
and hence virtually surface groups. Automaticity passes to direct products,
finite-index subgroups and finite extensions
\cite[Chap.~4]{ECH}, \cite[p.~13]{Rees}. This proves the corollary.

\lead{The common idea}
Fix a state of a trimmed deterministic automaton accepting unique
representatives. Any two loops there can be concatenated, yet distinct
loops must have distinct group labels. How much of the lattice near a
horizontal plane can these labels account for?

\par\medskip\noindent{\color{deep}\bfseries Why give two proofs?}\enspace
Chapter~\ref{ch:bi} proves nonbiautomaticity directly.
For any regular combing with uniqueness and a linear length bound,
the path for a typical long horizontal segment spends a positive fraction
of its time far out in the second plane. Two-sided fellow travelling
would keep the transverse positions uniformly bounded in probability.
With only right fellow travelling, Chapter~\ref{ch:auto} must keep the starting point fixed. To
recover information about the other end, we show that for suitable
pairs of paths \emph{the same difference of reading times can be computed
from either end}.

\clearpage
\markboth{Introduction}{The strip estimate and the direct proof}
\pdfbookmark[1]{Returns to a state and the direct proof}{introloops}
\noindent{\Large\bfseries\color{deep} Returns to a state}\par\medskip
\noindent
Fellow travelling is easy to arrange on $X\times Y=\HH^2\times\HH^2$.
Join orbit points by geodesics in the Euclidean product metric. If the
endpoints move a bounded distance, convexity bounds the distance at equal
fractions of the lengths. The lengths differ by a bounded amount, so the
same holds at equal times with endpoint waiting. Rounding unit samples
to the orbit adds bounded error and gives increments in a finite set by
properness. The difficulty is to make a finite automaton recognize the chosen paths.

An automatic structure supplies a regular language of representatives
whose paths from $1$ to adjacent vertices fellow travel synchronously.
We can arrange uniqueness and a linear length bound. For our fixed
lattice the only language hypotheses for the \emph{strip estimate} are
regularity and uniqueness. Let $\W_q$ be the loops at a state $q$ of a
trimmed deterministic automaton, $|w|$ the letter length and $a(w),b(w)$
the two displacements of the label at fixed basepoints. Compare the
first estimate, for every fixed $R$, with the second, for all large $R$.
\[
 \sum_{\substack{w\in\W_q,\ |w|\le N\\ b(w)\le R}}
        e^{-a(w)}=o(N),
 \qquad\qquad
 \sum_{\substack{g\in\G,\ a(g)\le N\\ b(g)\le R}}
        e^{-a(g)}\asymp_R N .
\]
Indeed, let $r$ be a covering radius of the orbit. A unit annulus of
radius $t$ in $X\times\{o_Y\}$ needs $\gg e^t$ centers with $b\le r$ and
$a\in[t-r,t+1+r]$. Each such band contributes weight bounded away from
zero. Take disjoint bands in $[0,N]$. Packing gives the upper bound.

\lead{Why returns to a state are scarce}
Prepending a first return can take a loop out of the strip.
We therefore form a limiting density $f$ on $\partial X\times Y$ from
\emph{all} loops. Failure of the strip estimate ensures $f\ne0$.
Prepending first returns $u$ gives
\[
       f\ge Pf,\qquad Ph=\sum_u h\circ u^{-1}.
\]
We recover the first return by cutting at the next visit to $q$.
Summing translates of $f^2-P(f^2)\ge0$ over loops gives a telescoping
sum bounded by $f^2$. The divergent strip weight forces equality
$f^2=P(f^2)$, so almost everywhere at most one first return contributes.
Contraction on $\partial X$ makes the transverse density constant in the
angle on its support. The second projections of the loops now preserve
a nonzero finite measure on $Y$, hence fix a point and commute.
Density of the first projection makes the second injective on $\G$.
Interchanging two different first returns contradicts uniqueness,
and powers of a single return have too little weight.

\medskip
\noindent{\Large\bfseries\color{deep} Chapter~\ref{ch:bi}. One moving segment}\par\smallskip
\noindent
Choose a frame with Haar probability on $\G\backslash G$. Round the ends
of a horizontal segment of length $n$ to the orbit and follow the normal
path. To make horizontal progress in $O(n)$ steps, at least $2cn$ visits
must be near the line in $X$, since projection contracts exponentially
far from it. If $cn$ of \emph{these} visits also lie in a fixed transverse
disk, some state accounts for $\gg n^2$ pairs. Each gives a loop
$w$ in a fixed strip. Recenter at the first visit. The second restricts
one ideal endpoint to an arc of size $O(e^{-a(w)})$. Summing over $O(n)$
integer positions along the line and applying the strip estimate gives
$o(n^2)$ expected pairs. Thus with probability tending to one at least
$cn$ reading times lie outside the disk, with $c$ independent of its radius.

Biautomaticity permits bounded changes at \emph{both} ends. Translate
the segment in $Y$. Haar invariance couples each transverse position to
its translate with bounded error. Two hyperbolics with disjoint fixed
point sets force uniform tightness, since otherwise a limit on the closed
disk would give a nonzero boundary measure invariant under both.
Averaging the tail bounds over time gives the contradiction.

\clearpage
\markboth{Introduction}{The proof of nonautomaticity}
\pdfbookmark[1]{The square and relative time}{introsquare}
\noindent{\Large\bfseries\color{deep} Chapter~\ref{ch:auto}. Reading time from either end}\par\medskip
\noindent
The translation in Chapter~\ref{ch:bi} moves the starting point. With
only right fellow travelling we keep that point fixed and vary the
other end around a square.

\lead{Finding a state}
In a random flat, round the integer points on the boundary of
$[N,2N]^2$ to the orbit and comb to them from $1$. Fellow travelling supplies a disk of $O(N^2)$
cells of bounded diameter. Its projection to the flat covers the square
apart from a bounded collar, by winding number. A cell far from the
flat projects to very small area. For each state on each path we discard cells at the last
$\lceil\epsilon N\rceil$ visits near the flat before padding. For small
$\epsilon>0$ we still cover half the square.

Sample the square uniformly. When possible, select a surviving cell above the point.
On a subsequence some state occurs there with probability bounded below
and has many later returns. Why sample by area? A prescribed prefix $p$
confines the frame directions to two shadows and the target to a set
of bounded area. Its probability is $O(e^{-a(p)-b(p)}/N^2)$.
Recentering gives a second shadow bound for the returns. The entrance
measure has bounded angular density, and the return measure has a
nonzero absolutely continuous part.

\lead{A stationary path}
Pair the resulting densities using the invariant measure on pairs of
ideal endpoints in each plane. Its singularity along the diagonal
makes finiteness an issue. The kernel cancels the two separate weights
and gives the weight of a single concatenated path, which has only
linearly many cuts. Thus the resulting measure is finite.
After normalization, advancing one letter preserves it. Along each
step the entrance density can only increase and the return density
can only decrease. Stationarity forces equality in both cases, leaving
only one possible edge in each direction almost surely.
At a given state, one point of $\partial X\times\partial Y$ determines
the entire past and another determines the entire future. Their joint law is equivalent to product measure on the
corresponding sets of angles.

Here the strip estimate gives escape in both planes. At an independent uniform
time in $\{1,\dots,N\}$ both displacements tend to infinity in
probability. This suffices for contraction on both boundary circles
without a positive speed estimate.

\lead{Relative time}
Mark a path by its current group vertex and state. For paths with the
same ideal data, recurrence shows that a uniform bound on the distance
between their pasts is also a bound throughout their futures, almost
surely. To compare their times, let $\ell$ be normal form length and
take limits of
\[
                     H_h(p)=\ell(hp)-\ell(h).
\]
These functions play the role of horofunctions. Sampling them together
with reversed normal paths gives, at almost every past angle, a fixed finite
number $k$ of classes of pasts under the relation of staying a bounded
distance apart. For a past with vertices $p_{-j}$ we read off a time
$\limsup_j(H(p_{-j})+j)$ using a compatible limit $H$. Within a class
we average the \emph{difference} of two such times. Advancing one
marker adds one to its time. Advancing both preserves
the difference.

Hold the future fixed and vary the past. Forward iteration contracts
the past angles in probability at uniform random times. By this Hopf
argument the difference is constant on each overlap where it is
defined. It can therefore be read from the future as well. The countably
many overlap constants generate a countable subgroup $D<\R$.

\lead{Rigidity}
Each $\gamma\in\G$ carries the $k$ past classes over $\xi$ to those
over $\gamma\xi$, translating their time coordinates. This gives a
boundary cocycle with values in $D^k\rtimes\mathfrak S_k$, given the discrete
topology. Compatibility with the analogous future cocycle lets us
choose coordinates in which the past cocycle takes values in a finite
subgroup. Advance $n$ letters and translate the new vertex back to $1$.
The time coordinate has increased by $n+O(1)$, yet stationarity gives
it its original distribution. This is impossible.

\clearpage
\markboth{Introduction}{Related results and methods}
\pdfbookmark[1]{Related results and methods}{introcontext}
\noindent{\Large\bfseries\color{deep} Related results and methods}\par\medskip
\noindent
Consider products of two locally finite trees, a hyperbolic plane and
a tree, or two hyperbolic planes. A group acting geometrically by cubical
automorphisms on a product of trees is biautomatic by Niblo and Reeves
\cite{NR}, regardless of irreducibility. Hughes and Valiunas
\cite[Thm.~A and \S1.1]{HV} constructed a nonbiautomatic lattice acting
on $\HH^2\times T_{24}$, where $T_{24}$ is the $24$-regular tree.
They restrict a putative biautomatic structure to a surface group
stabilizing a tree vertex and extend its stable normal form length
to geodesic currents. For the bidisk lattices of our theorem both projections are
injective, so no nontrivial subgroup acts in just one factor. We use
the semigroup of returns to a state. Our comparison of reading times
applies even when neither path is periodic.

\lead{Two consequences}
Leary and Minasyan \cite{LM} used commensurators of abelian subgroups
to construct nonbiautomatic $\mathrm{CAT}(0)$ groups. They asked whether
every residually finite $\mathrm{CAT}(0)$ group is biautomatic
\cite[Question~12.4]{LM}. Chapter~\ref{ch:bi} gives a negative answer.
Indeed, $\G$ acts geometrically on the bidisk with the Euclidean product
metric. It is finitely generated by cocompactness and linear by the
faithful adjoint representation of $G$, hence residually finite by
Mal'cev's theorem. Chapter~\ref{ch:auto} shows that these groups even
fail to be automatic.

Both planes are proper minimal $\mathrm{CAT}(-1)$ spaces and $\G$
preserves each factor. By Hughes \cite[Cor.~3.3]{Hughes}, $\G$ is
hierarchically hyperbolic. Thus \emph{a hierarchically hyperbolic group
need not be automatic}. This refutes the first of the two statements
listed in \cite[Cor.~B]{HV}. Our argument leaves open whether the
particular group in \cite[Question~1.1]{HV} is automatic. It uses equal
reading times and gives no conclusion about asynchronous automaticity.

\lead{What rigidity is used}
Chapter~\ref{ch:bi} needs no higher-rank rigidity. In Chapter~\ref{ch:auto}
we prove Proposition~\ref{au:rigid} for pairs of boundary cocycles.
They lift the actions of opposite triangular subgroups and the lifts
agree on the diagonal after a change of coordinates. Diagonal conjugation
gives commutation across factors. Ergodicity of each factor and continuity
of the lifts force local multiplication, giving an action of the universal
cover of $G$. Only at the last algebraic step do we use the Margulis
normal subgroup theorem \cite[Thm.~17.1.1]{Morris}, to exclude nonzero
real characters of finite-index subgroups of $\G$.

\medskip
\noindent\textbf{Reading the chapters.}
Each chapter proves the strip estimate independently.
Sections~\ref{bi:machines}--\ref{bi:density} give the direct proof.
Sections~\ref{bi:ray}--\ref{bi:entrance} treat random rays and an application
to right fellow travelling.

\medskip
\noindent{\Large\bfseries\color{deep} Contents}\par
\smallskip
\noindent\hyperref[ch:bi]{\textbf{Chapter 1.\quad Nonbiautomaticity}}\hfill\pageref{ch:bi}\par
\smallskip
{\small
\guide{bi:machines}{Two-sided fellow travelling}
\guide{bi:exc}{Excursions of a horizontal combing}
\guide{bi:tight}{Two hyperbolics and a uniform tail bound}
\guide{bi:density}{The strip estimate for loops}
\guide{bi:ray}{Excursions along random rays}
\guide{bi:entrance}{Entrances to an active state}
}
\medskip
\noindent\hyperref[ch:auto]{\textbf{Chapter 2.\quad Nonautomaticity}}\hfill\pageref{ch:auto}\par
\smallskip
{\small
\guide{au:prelim}{Preliminaries}
\guide{au:sec:locate}{Locating a recurrent component}
\guide{au:sec:shift}{The stationary shift}
\guide{au:compare}{Comparing paths}
\guide{au:sec:clock}{Relative time}
\guide{au:cocycles}{Two boundary cocycles}
\guide{au:opposite}{Rigidity for opposite boundary cocycles}
\guide{au:stripproof}{The strip estimate for paths}
}
\smallskip
\noindent\hyperref[allrefs]{\textbf{References}}\hfill\pageref{allrefs}\par
\fi

\ifdefined\LongOnly\else

\chapter{Nonbiautomaticity}\label{ch:bi}
\ifcombined\else\paperbyline\medskip\fi
\begin{theorem}\label{bi:main}
Let $\G$ be a uniform lattice in $G=A\times B$, where
$A=B=\PSL$. If both projections are dense, then $\G$ is not
biautomatic.
\end{theorem}

\noindent
We give a direct proof. Round the endpoints of a horizontal segment
of length $n$ in a random frame and follow the normal path between them.
There is a $c>0$ such that, for each fixed disk about the origin in
the second plane of this frame, the path spends at least $cn$ reading times
outside that disk with probability tending to one. Two-sided fellow
travelling makes the probability of being outside a sufficiently large
disk uniformly small at each time. Averaging gives the contradiction.

Let $X,Y$ be hyperbolic planes of curvature $-1$ with basepoint
$o=(o_X,o_Y)$. Use the maximum metric on $X\times Y$. For
$g=(g_A,g_B)\in G$ write
\[
       a(g)=d_X(o_X,g_Ao_X),\qquad b(g)=d_Y(o_Y,g_Bo_Y).
\]
Use the same notation for displacements in the individual factors.
Normalize Haar measure $m$ on $G$ to give mass one to a relatively
compact Borel fundamental domain $Q$ for $\G\backslash G$.
Choose $Q$ to meet each coset once and write $[g]=p$
when $g\in pQ$. Thus $[g]o$ is a bounded distance from $go$.
Only density of the first projection will be needed in the direct proof.

\section{Two-sided fellow travelling}\label{bi:machines}
Suppose $\G$ is biautomatic. Use a regular language over a finite
alphabet in $\G$ mapping onto $\G$, with synchronous padded machines
for equality and for multiplication by a letter on either side.
Retain the shortlex least representative of each element. Indeed
the pairs of equivalent accepted words whose second member precedes
the first in shortlex order form a synchronous regular relation.
Projecting to the first tape and taking the complement in the original
language gives a regular transversal. Restrict the padded relations
to this transversal on both tapes. They remain regular, and we may
include in the states the information needed to enforce legal padding.

Here is the fellow travelling argument in this convention. For
each state on an accepting path in a multiplier machine, fix one
accepting continuation. Suppose the two prefixes have group labels
$p,q$ and the continuation has labels $u,v$, ignoring padding.
For a multiplier $s$ we obtain
\[
 \begin{array}{lll}
 \text{right multiplication} & pus=qv &\Longrightarrow\quad p^{-1}q=usv^{-1},\\
 \text{left multiplication}  & spu=qv &\Longrightarrow\quad q^{-1}sp=vu^{-1}.
 \end{array}
\]
There are finitely many possible differences. Hence normal paths with
the same start and adjacent ends fellow travel synchronously. The
second bound compares paths with adjacent starts and the same end.
Chaining gives a uniform bound whenever both starts and both ends
are a bounded distance apart. All paths wait at their terminal vertex.

Use a trimmed deterministic automaton for the transversal. A path
between two specified states is determined by its group label. Indeed,
adjoin a fixed entrance at the first state and a fixed accepting exit
at the second. In particular no nonempty loop represents $1$, and a
path cannot visit the same group vertex twice at the same state.
For adjacent endpoints the longer path, after the shorter has stopped,
therefore has boundedly many steps left. Its vertices lie in a fixed
ball about the shorter endpoint and its state--vertex pairs are distinct.
It follows that the normal form length is Lipschitz in a word metric.

If instead one requires the language and its inverse to be automatic,
both inherit right fellow travelling after the same shortlex selection.
Reversing the inverse paths gives fellow travelling from the common end
for adjacent starts. The bounded length difference lets us synchronize
from the starts. See also Amrhein \cite[Thm.~6]{Am}, whose finite-to-one
hypothesis holds after selection.

\section{Excursions of a horizontal combing}\label{bi:exc}
Let $\alpha(t)=a_t o_X$ be a unit-speed line, where $(a_t)$ is a
one-parameter group in $A$. Choose $g$ in $Q$ with probability
$m|_Q$ and put $x_n=[g(a_n,1)]$. Follow the normal form from $1$
to $x_n$ with prefix vertices $p_i$ and length $\ell$.
Let $\ell_0$ be the length of the normal form of $1$.
Consecutive rounded endpoints $x_j,x_{j+1}$ are a bounded distance
apart by properness of the orbit map. Since $x_0=1$, the Lipschitz
bound gives $\ell\le\ell_0+Cn\le Ln$ for $n\ge1$ and a fixed integer
$L\ge1$. Wait at the endpoint after time $\ell$. In the moving
frame put
\[
        (X_i,Z_i)=g^{-1}p_i o,\qquad 0\le i\le Ln .
\]
The endpoints are within a fixed distance of $(\alpha(0),o_Y)$ and
$(\alpha(n),o_Y)$, respectively.

We use $w$ for an automaton path and also for its group label. Write
$|w|$ for its letter length. The following estimate is proved in
Section~\ref{bi:density}. For this lattice it requires only regularity
and uniqueness of the representatives.

\begin{lemma}[Strip estimate]\label{bi:strip}
Let $\W$ be all loops at one state, including the empty loop.
For every fixed $R$,
\[
               \sum_{\substack{w\in\W,\ |w|\le N\\ b(w)\le R}}
                   e^{-a(w)}=o(N).
\]
\end{lemma}

\begin{proposition}[Excursions]\label{bi:haar}
There is a $c>0$ such that for every fixed $R$,
\[
       \Pr\big(\#\{0\le i<Ln:d_Y(Z_i,o_Y)>R\}\ge cn\big)
                      \longrightarrow 1.
\]
\end{proposition}
\begin{proof}
\emph{Horizontal progress.}
Take $M\ge1$ bounding the first displacement of every letter.
Write $t$ for the signed coordinate of nearest projection to $\alpha$.
In Fermi coordinates the metric is $dr^2+\cosh^2(r)\,dt^2$.
Thus each step changes $t$ by at most $M$. If the initial vertex
has distance greater than $D>M$ from $\alpha$, the segment joining
the two vertices stays at distance at least $D-M$. Hence that step
changes $t$ by at most $M/\cosh(D-M)$.

Choose $D$ so large that $LM/\cosh(D-M)<1/4$. Total signed
progress is $n-O(1)$. Consequently, for all large $n$ at least $2cn$
indices $i<\ell$ have $d_X(X_i,\alpha)\le D$, for some fixed $c>0$.
Moreover $|t(X_i)|=O(n)$ throughout the path.

\ass{Pairs of visits}
Fix $R$ and a state $q$. Let $H_q$ count the indices just found with
state $q$ and $d_Y(Z_i,o_Y)\le R$. For two such visits $i\le k$ put
$p=p_i$ and let $w$ be the intervening loop, empty if $i=k$. Then
\[
                  p_k=pw,\quad |w|\le Ln,\quad b(w)\le 2R .
\]
Choose a nearest integer $j$ to $t(X_i)$, breaking ties downwards.
It may be negative, but $|j|\le Kn$ for a fixed $K$. For this sample and state, the triple $(j,w,p)$ determines
the pair. Indeed $p,q$ recover $i$, and $k=i+|w|$. Recording $p$
itself allows for finite point stabilizers.

Recenter at the first visit by putting $y=p^{-1}g(a_j,1)$. We have
\[
 d(y^{-1}o,o)\le T:=\max(D+1,R),\qquad
             d_X(w_Ao_X,y_A\alpha)\le D .
\]
The second inequality uses the full line, so it makes no assumption on
the order of the projections of the two visits.

\ass{One shadow}
In the centered disk put $x=w_Ao_X$ and $h=y_Ao_X$. Take a point
on $y_A\alpha$ within $D$ of $x$ and choose a half-line of $y_A\alpha$
from $h$ containing that point. Write $\xi$ for its endpoint. For $z$ farther out on this ray,
\[
       d(o_X,x)+d(o_X,z)-d(x,z)\ge 2a(w)-2T-2D .
\]
Indeed the distance from $h$ to the chosen point is at least
$a(w)-T-D$. Letting $z$ tend to $\xi$ in the disk distance formula
gives
\[
           |x-\xi|/(1+|x|)\le e^{T+D-a(w)} .
\]
Let $E_w$ consist of frames satisfying the radius bound $T$ for which
one of the two ideal endpoints lies within $2e^{T+D-a(w)}$ of $x$.
The radius bound defines a compact set invariant under left rotations
about $o_X$. For either sign its endpoint measure is therefore a finite
multiple of angular measure. It follows that
$m(E_w)\le C_{D,R}e^{-a(w)}$.

\ass{Unfolding}
For fixed $j,w$, the translates $p^{-1}Q$ partition $G$. Since $G$ is
unimodular we may also translate on the right, giving
\[
 \sum_{p\in\G}\int_Q\one_{E_w}\big(p^{-1}g(a_j,1)\big)\,dm(g)=m(E_w).
\]
This sum includes every possible first vertex, even though the choice
of that vertex depends on the path. There are at least $H_q^2/2$
pairs with $i\le k$. Summing over $j$ and $w$ and applying
Lemma~\ref{bi:strip} gives
\[
   \E H_q^2\le 2(2Kn+1)C_{D,R}
     \sum_{\substack{w:q\to q,\ |w|\le Ln\\ b(w)\le2R}}
             e^{-a(w)}=o(n^2).
\]
By Cauchy--Schwarz and finiteness of the state set,
$\E(\sum_qH_q)^2=o(n^2)$. With probability tending to one fewer than
$cn$ of the indices with $d_X(X_i,\alpha)\le D$ and $i<\ell$ lie in
the transverse disk. There are at least $2cn$ such near-line indices
before imposing the disk condition, so at least $cn$ lie outside.
Padding preserves this lower bound.
\end{proof}

\ass{Why the lattice matters}
For a product of two uniform surface lattices, read shortlex geodesics
in the two factors in succession. In a bounded fundamental domain
the rounded horizontal endpoints have second components in a fixed
finite set. Thus the entire transverse path stays in a fixed disk.
The preceding pair count would contradict this if the strip estimate
held at every state.

\section{Two hyperbolics and a uniform tail bound}\label{bi:tight}
\begin{proof}[Proof of Theorem~\ref{bi:main}]
Fix $n,i$ and abbreviate $Z_i(g)$ to $Z(g)$. For $u\in B$ put
\[
       p=[g(1,u)],\qquad v(g)=p^{-1}g(1,u)\in Q .
\]
The map $v$ is right translation on the quotient in these coordinates,
so it preserves $m|_Q$. If $x'_n=[v(g)(a_n,1)]$, compare the path
from $1$ to $x_n$ with the path from $p$ to $px'_n$. The endpoints of the
second path approximate $g(1,u)o$ and $g(a_n,1)(1,u)o$,
since the two translations commute. The changes at both ends are
bounded in terms of $u$ alone. The second coordinate of the translated
path in the $g$-frame is $uZ(v(g))$.
Two-sided fellow travelling and iteration give
\[
 d_Y(Z(g),uZ(v(g)))\le C_u,\qquad
 d_Y(Z(g),u^kZ(v^k(g)))\le kC_u.
\]
These bounds hold uniformly in $n,i$, including padding.

Let $\nu$ be the law of $Z$ and let $B_r$ be the closed disk of
radius $r$ about $o_Y$. We claim that for every $r$ there is $R>r$,
independent of $n,i$, such that
\begin{equation}\label{bi:tail}
                       2\nu(B_R^c)\le\nu(B_r^c).
\end{equation}
Choose two hyperbolics in $B$ with four distinct fixed points.
Take pairwise disjoint open neighborhoods $U_u^-,U_u^+$ of their
repelling and attracting points in the closed disk. For each $u$ choose
$k$ so large that $u^k$ sends the complement of $U_u^-$ into a smaller
neighborhood whose closure lies in $U_u^+$.

Fix these powers before choosing $R$, so the errors $kC_u$ are fixed.
Put $x=Z(v^k(g))$. If $x$ is sufficiently far out and $x\notin U_u^-$,
then $Z(g)$ lies in $U_u^+\cap B_r^c$. Indeed $u^kx$ tends to
infinity with $x$, and a bounded hyperbolic error there gives an
arbitrarily small Euclidean error. Since $x$ also has law $\nu$, for
all sufficiently large $R$ we obtain
\[
       \nu(B_R^c)\le \nu(U_u^-\cap B_r^c)+\nu(U_u^+\cap B_r^c).
\]
Use the larger of the two radii and add. The four neighborhoods are
disjoint, proving \eqref{bi:tail}.

Iteration gives a single $R$ for which every tail probability is
at most $c/(4L)$. The expected number of times outside $B_R$ is
at most $cn/4$ by summing over the $Ln$ times, whereas
Proposition~\ref{bi:haar} gives a lower bound $cn(1-o(1))$.
\end{proof}

\ass{A boundary formulation}
Choose the time independently and uniformly in $\{0,\ldots,Ln-1\}$.
Pass to a weak limit of the laws of $Z$ on the closed disk. For every
open disk about $o_Y$ its complement in $\overline Y$ is closed and has
limiting measure at least $c/L$ by Proposition~\ref{bi:haar} and the
closed-set inequality. Exhausting $Y$ by these disks gives boundary
mass at least $c/L$.

For each fixed $u$ take a further limit of the joint laws of
$Z(g),uZ(v(g))$. The first marginal is unchanged, and the second
is its $u$-translate. Bounded hyperbolic distance forces equality
whenever either coordinate reaches the boundary. The boundary
measure is thus invariant under both hyperbolics, which is impossible
since a finite invariant measure must be supported on the fixed points
of each.

\section{The strip estimate for loops}\label{bi:density}
\begin{proof}[Proof of Lemma~\ref{bi:strip}]
Suppose that for some $R$ and $c>0$ we have
\[
          \sum_{\substack{w\in\W,\ |w|\le N\\ b(w)\le R}}e^{-a(w)}\ge cN
\]
along a subsequence. In this proof $M\ge1$ bounds
the first displacement of a letter.
Use the disk model centered at $o_X$ with normalized angle $\sigma_X$.
For $s=e^{-1/N}$ form the following measure on $\overline X\times Y$
using \emph{all} loops
\[
 \mu_s=(1-s)\sum_{w\in\W}s^{|w|}e^{-a(w)}\,
        \delta_{w_Ao_X}\otimes e^{-2d_Y(z,w_Bo_Y)}\,dz ,
\]
where $dz$ is area. We need only local finiteness until we have
separated the images of the first returns.

\smallskip
\noindent\textit{A nonzero limit.}
For fixed $z$, put $a(w),d_Y(z,w_Bo_Y)$ in unit shells with integer
lower ends $j,k$. The number of loops in these shells with first
direction in an arc $I$ is $O((1+e^j|I|)e^k)$ by packing. Indeed
loop labels are distinct, orbit multiplicities are bounded, and a
fixed thickening widens $I$ by $O(e^{-j})$. In the innermost shell
we can allow all directions. Since $a(w)\le M|w|$, the weighted
sum at $z$ is bounded by a constant times
\[
 (1-s)\sum_{j,k\ge0}s^{j/M}(e^{-j}+|I|)e^{-k}
       \ll_M 1-s+|I|,
\]
uniformly in $z$. For bounded $j$ the contribution is $O(1-s)$.
Thus we have uniformly bounded mass over compact subsets of $Y$
and can pass to a vague limit. It is supported on $\partial X\times Y$,
and the arc bound gives a bounded density $f(\xi,z)$ with respect
to $d\sigma_X(\xi)\,dz$.

Write $B_t$ for the closed ball about $o_Y$ of radius $t$. Since
$s^N=e^{-1}$, the loops in the assumed strip sum give
\[
 \mu_s(\overline X\times B_1)\ge
     cN(1-s)e^{-1-2(R+1)}\operatorname{area}(B_1).
\]
The right side has positive limit. The compact-set inequality for
vague convergence therefore gives $f\ne0$.

For almost every $\xi$, $f(\xi,\cdot)$ is either positive almost
everywhere or zero almost everywhere. Indeed the kernels at $z,z'$ differ by
a factor at most $e^{2d_Y(z,z')}$. Tensor with area in the unused
variable, test against compactly supported nonnegative continuous
functions on $\overline X\times Y\times Y$ and pass to the limit. This gives
$f(\xi,z)\le e^{2d_Y(z,z')}f(\xi,z')$ for almost every triple.
Thus $\{f>0\}=E\times Y$ modulo null sets, with $\sigma_X(E)>0$.

\smallskip
\noindent\textit{First returns have disjoint images.}
Let $\mathcal F$ consist of the
nonempty loops with no intermediate visit to the chosen state. For a nonnegative function $h$ set
\[
                 Ph=\sum_{u\in\mathcal F} h\circ u^{-1},
           \qquad u(\xi,z)=(u_A\xi,u_Bz).
\]
We claim that $f\ge Pf$. For any finite set of first returns $u$,
prepend each $u$ to \emph{all} loops. The resulting families are
disjoint since the first return is recovered at the next visit to the
chosen state. The strip restriction was used only to obtain nonzero mass.

For a fixed $u$, the measure of its family is obtained by multiplying
each term for $w$ by the factor
\[
 s^{|u|}e^{a(w)-a(uw)}
     =s^{|u|}\exp\big(d_X(o_X,x)-d_X(o_X,u_Ax)\big),
     \qquad x=w_Ao_X,
\]
and then pushing forward by $u$. The second kernel is translated exactly, since $u_B$ is an isometry.
The exponential extends continuously to the forward derivative
$|u_A'(\xi)|$ by the disk formula. As $s\to1$ this derivative
cancels the angular Jacobian of the pushforward, so the family
has limiting density $f\circ u^{-1}$. Sum over the finite set and
then exhaust $\mathcal F$ to obtain the claim.

Put $D=f^2-P(f^2)\ge0$ since $f^2\ge(Pf)^2\ge P(f^2)$. Telescoping gives
\[
 \sum_{m=0}^j P^mD=f^2-P^{j+1}(f^2)\le f^2.
\]
By unique first-return factorization, including the empty loop,
$\sum_{w\in\W}D\circ w^{-1}=\sum_{m\ge0}P^mD\le f^2$.
For $b(w)\le R$ we have $w_B B_t\subset B_{t+R}$ and
$|w_A'|\ge e^{-a(w)}$. Integrate over $\partial X\times B_{t+R}$
and change variables in each term. Every finite family $E_0$ of
loops in the strip therefore satisfies
\[
 \int_{\partial X\times B_{t+R}} f^2
 \ \ge\ \Big(\sum_{w\in E_0}e^{-a(w)}\Big)
               \int_{\partial X\times B_t}D .
\]
The left side is finite by local boundedness. The strip sum diverges,
so $D=0$ almost everywhere since $t$ is arbitrary.

Equality in $f^2\ge(Pf)^2\ge P(f^2)$ implies that at most one summand
is positive and $f=Pf$. Thus the $u_AE$ are disjoint modulo null sets
and lie in $E$. Iteration gives almost everywhere
\begin{equation}\label{bi:eq}
             f(w_A\xi,w_Bz)=f(\xi,z)\qquad(\xi\in E,\ w\in\W).
\end{equation}
For distinct loops of the same letter length neither can be a proper
prefix of the other. After their common initial returns they split at
different first returns, so their images of $E$ are disjoint modulo
null sets. Consequently
\[
 \sigma_X(E)\ge\sum_{w\in\W,\ |w|=n}\sigma_X(w_A E)
        \ge \sigma_X(E)\sum_{w\in\W,\ |w|=n}e^{-a(w)}.
\]
Since $\sigma_X(E)>0$, the sum of the weights at each length
is at most one. This gives a uniform bound on the total mass of
$\mu_s$, as the second kernel has constant finite integral and
$(1-s)\sum_{n\ge0}s^n=1$. Hence $f$ is integrable.

\smallskip
\noindent\textit{The density is independent of angle on $E$.}
Put $F(\xi)=f(\xi,\cdot)\in L^1(Y)$. Take arcs of radius $e^{-a(w)}$
about the directions of $w_Ao_X$ for $b(w)\le R$ and $a(w)\ge1$.
They have bounded overlap in each unit $a$-shell by packing.
Their lengths up to $a\le MN$ sum to $\gg N$ along our subsequence.
Thus infinitely many shells have arc union of measure at least some
$\kappa>0$. Every tail union has measure at least $\kappa$, so their
limsup has positive measure.

Take a point of approximate continuity $\theta$ of $F$ in this limsup.
Such points have full measure by the density theorem applied to inverse
images of a countable base of $L^1(Y)$. We need not assume $\theta\in E$.
Take corresponding loops $w$ with $a(w)\to\infty$. Outside an arc of radius $\delta$ about the
direction of $w_A^{-1}o_X$, the map $w_A$ sends the circle within
$C_\delta e^{-a(w)}$ of $\theta$. Indeed up to rotations it multiplies
the tangent of the half-angle by $e^{-a(w)}$. For any $\epsilon>0$ the set
in that target arc where $\|F-F(\theta)\|_1>\epsilon$ has length
$o(e^{-a(w)})$. Its preimage has length $o(1)$ since
$|(w_A^{-1})'|\le e^{a(w)}$. Letting $\delta\to0$ gives $F(w_A\xi)\to F(\theta)$ in measure.
But by \eqref{bi:eq}, for almost every $\xi,\xi'\in E$,
\[
 \|F(w_A\xi)-F(w_A\xi')\|_1=\|F(\xi)-F(\xi')\|_1.
\]
The left side tends to zero in measure on $E^2$, whereas the right
side is independent of $w$. Hence $F$ is essentially constant on $E$.

The common value is nonzero since $f\ne0$ and $f$ vanishes off
$E\times Y$. By \eqref{bi:eq} it gives a finite measure on $Y$
invariant under every $w_B$, hence also under the group they generate.
A disk carrying more than half the mass meets all its translates,
so its center has bounded orbit. The group fixes the circumcenter
of this orbit and thus lies in an abelian group of rotations.

The projection of $\G$ to $B$ is injective. Indeed its kernel
is a closed discrete subgroup of $A$ normalized by a dense subgroup,
hence normal in $A$. Each conjugacy orbit in it is connected, so the
kernel is central and therefore trivial.

Two distinct first returns $u,v$ would now commute. But the loops
$uv$ and $vu$ have different first returns, contradicting uniqueness
of the path with that label. With no first return only the empty
loop remains. With a single first return $u$ the loops are the
distinct powers of $u$. Since $b(u^k)$ is bounded, properness gives
$a(u^k)\to\infty$. The averages of $e^{-a(u^k)}$ tend to
zero, so the sum up to $k\le N/|u|$ is $o(N)$. This is again a
contradiction.
\end{proof}

\section{Excursions along random rays}\label{bi:ray}
The direct proof is complete. We now give a version of the excursion
argument for random rays, using only a bound on angular density in
place of Haar measure on frames. We will apply it to continuations
from a prescribed state.

Keep the lattice and the notation for its displacements. We now require
only a trimmed deterministic automaton accepting one representative of
each group element. Lemma~\ref{bi:strip} applies, since its proof uses
uniqueness and the first-return decomposition.

\begin{theorem}[Excursions along rays]\label{bi:escape}
Let $r_\xi$ be the unit ray from $o_X$ to a random ideal point of
uniformly bounded angular density, allowing the law to vary with $n$. Consider an automaton path of length at most
$Ln$, translated to start at a lattice point, with orbit vertices $p_i o$, counted before padding.
Suppose its ends are within a fixed distance of the respective ends of
$(r_\xi([0,n]),o_Y)$. The path may depend measurably on $\xi$ and on other random data.
The length coefficient $L$, the endpoint error and the density bound
are uniform in $n$.

For each fixed $R$ the expected number of integers $0\le j\le n$
with $(r_\xi(j),o_Y)$ within $R$ of some $p_i o$ is $o(n)$.
There is $c>0$ such that for every fixed $R$, with probability tending to one
at least $cn$ indices $i$ satisfy $b(p_i)>R$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{bi:escape}]
Let $H$ count the integer hits. Choose a witnessing visit for each
hit by a fixed rule and color the hit by the state of the witness.
For two hits $j<k$ of the same color the witnesses are
$\lambda,\lambda h$ with $h=w^{\pm1}$ for a loop $w$,
$b(w)\le 2R$ and $|a(w)-(k-j)|\le 2R$. The sign allows the witnesses to occur in reverse order along the
path. If they coincide, $w$ is empty.
For given $j,k,h$ there are $O_R(e^j)$ possible $\lambda$ by packing, since
$|a(\lambda)-j|\le R$ and $b(\lambda)\le R$.
For each, the second hit restricts $\xi$ to a shadow of angular size
$O_R(e^{-k})$. Under the original angular law the union of these
shadows thus has probability $O_R(e^{j-k})=O_R(e^{-a(w)})$.
This estimate requires no conditioning on the chosen witnesses. For fixed
$j,w$ there are $O_R(1)$ choices of $k$. Lemma~\ref{bi:strip} now gives
$o(n^2)$ expected same-color pairs, since $|w|\le Ln$. With $s$
states there are at least
$(H^2/s-H)/2$ such pairs. Since $H\le n+1$, we have
$\E H^2=o(n^2)$ and hence $\E H=o(n)$.

Let $M\ge1$ bound the first displacement of a letter. At least
$c_0 n$ vertices are within a fixed distance of the segment in
$X$ alone. Indeed join successive first coordinates by edges of length at
most $M$. In Fermi coordinates $dr^2+\cosh^2(r)\,dt^2$, clip $t$ to
$[0,n]$. The total signed progress is $n-O(1)$. Edges missing the
$D$-neighborhood of the segment contribute at most $LMn/\cosh D$
in absolute progress. Indeed wherever the clipped coordinate varies,
orthogonal projection to the line lies on the segment, so the distance
to the line is at least $D$ on those portions of the edges.
Choose $D$ to make the bound less than $n/3$ and count
initial vertices of the other edges. These lie within $D+M$ of the segment.

Of these vertices only $o(n)$ in expectation lie within $R$ of $o_Y$.
They give hits for an enlarged radius, and each hit accounts for boundedly
many vertices by packing, since a lattice point cannot recur at the same
state. Apply Markov's inequality with $c=c_0/2$.
\end{proof}

\section{Entrances to an active state}\label{bi:entrance}
We retain the regular transversal and assume only right fellow travelling,
so paths from a common start to nearby endpoints fellow travel
synchronously. Call a state $q$ \emph{active}
if, for some $R,c>0$ and infinitely many $n$, the set
\[
 E_n=\{h:\text{an accepting continuation from }q\text{ represents }h,
          \ |a(h)-n|\le R,\ b(h)\le R\}
\]
has size at least $ce^n$. Prepending a fixed path shows that predecessors
of active states are active. Indeed left multiplication preserves
distinctness and changes both displacements by bounded amounts.

For example, the initial state is active. Round a sufficiently
separated net on the circle of radius $n$ in $X$, keeping the second
coordinate at $o_Y$. One can choose $\gg e^n$ points with separations
larger than twice the rounding error, so their rounded labels are
distinct.

\begin{theorem}\label{bi:entrances}
Let $q$ be active. Fix a state $r$ and $D>0$. Among paths
$u:r\to q$ with $u_Ao_X$ in a prescribed disk of radius $D$, the
labels lie in boundedly many left cosets of abelian subgroups of $\G$.
If $q$ has two distinct first returns, the number of such paths is
itself bounded. The bounds are uniform in the center of the disk.
\end{theorem}
\begin{proof}
Start with paths from the initial state, called entrances.
Sample $h$ uniformly from the indicated large $E_n$ and follow its
unique accepting continuation from $q$, starting at $1$. Prepending
a fixed entrance gives a normal form, hence a linear bound $Ln$ on
the continuation length by the Lipschitz bound and the orbit
quasi-isometry. Choose $\xi$ uniformly in the arc of radius $e^{-n}$
about the direction of $h_Ao_X$. Its marginal density is bounded
by a constant $C$ since packing permits only boundedly many $h$
for each $\xi$ and $|E_n|\ge ce^n$. Also $(r_\xi(n),o_Y)$ stays
within bounded distance of $ho$.

Independently sample a uniform reading time in $\{0,\ldots,Ln\}$,
padding at the end. Take a subsequence on which the second-coordinate
law converges on $\overline Y$. By Theorem~\ref{bi:escape} the
lower limit of the probability of being outside any fixed open disk
about $o_Y$ is bounded below by a positive constant independent of its
radius. The closed-set inequality gives a nonzero boundary part $\nu$
of the limit.

\ass{Comparing entrances}
Fix a Borel rounding rule with bounded error. For each $x\in A$
round $(x r_\zeta(n),o_Y)$, with $\zeta$ uniform on the circle.
Sample the normal form from $1$ to the rounded endpoint at the same
independent uniform time, again with end padding. Pass to a further
subsequence for this $x$ and let $\mu_x$ be the boundary part of the
limiting second-coordinate law. This choice precedes the choice of
the entrance $u$ to be compared. We claim that for every entrance
$u$ with $a(x^{-1}u_A)\le D$,
\[
             \mu_x\ge c_D(u_B)_*\nu,\qquad c_D=(Ce^D)^{-1}.
\]

Indeed replace the uniform $\zeta$ by $x^{-1}u_A\xi$. The density
of this angle is at most $Ce^D$ by the inverse derivative bound.
The joint law of the modified angle and time is therefore dominated
by $Ce^D$ times the product of the two uniform laws. This domination
passes to the rounded sample and to any further weak limit.

The rays $x r_\zeta$ and $u_A r_\xi$ start within $D$ and have the
same ideal endpoint. Hence the rounded point is a bounded distance
from $uh\,o$, allowing the bound to depend on the fixed $u$. The word
for $uh$ is exactly $u$ followed by the continuation for $h$.
Right fellow travelling and the time shift $|u|$ put the modified
sample a bounded distance from the $u_B$-translate of the continuation
sample. Pass to a further joint limit for this $u$. The boundary
parts coincide, so $(u_B)_*\nu\le Ce^D\mu_x$. Only the density
bound needs to be uniform in $u$.

\ass{Bounding the number of entrances}
If $\nu$ has an atom $\theta$, there are boundedly many possible
$u_B\theta$. Each fiber lies in a left coset of $\operatorname{Stab}_\G(\theta)$.
This stabilizer is abelian. Indeed its image in $B$ is conjugate
into the affine group, so a nontrivial commutator would project to
a parabolic by injectivity of the second projection. This is impossible.
For the Euclidean product metric every lattice element attains its minimum
displacement, hence so do both projections. Indeed, move a minimizing
sequence into a compact set by lattice elements. Properness leaves only
finitely many conjugates of the given element, so a subsequence gives
a minimum.

If $\nu$ is nonatomic put $\rho=\nu$ and $c'_D=c_D$. If $\nu$ has
an atom $\theta$, it remains to consider the case of two distinct
first returns at $q$. Then the loop orbit of $\theta$ is infinite.
Otherwise each
first return permutes that finite orbit, so positive powers of the two
first returns fix $\theta$. These powers would commute, contradicting
the fact that distinct loops at $q$ have distinct labels.

In this atomic case choose three loops $t_1,t_2,t_3$ taking $\theta$ to distinct
points and let $\rho=\sum_i ((t_i)_B)_*\nu$. Apply the comparison to
the entrances $ut_i$ with $D'=D+\max_i a(t_i)$. Adding and dividing
by three gives $\mu_x\ge c'_D(u_B)_*\rho$ with $c'_D=c_{D'}/3$.

In either case take a product $K$ of three disjoint closed arcs of
positive $\rho$-mass. It is compact in the space of distinct triples.
The sets $u_B K$ have uniformly positive $\mu_x^{\otimes3}$-mass.
A maximal disjoint subfamily has bounded size. Intersection of $u_B K$
and $v_B K$ puts $v_B^{-1}u_B$ in a fixed compact set by properness
on distinct triples. Also $a(v_A^{-1}u_A)\le2D$. Discreteness and
uniqueness therefore leave only boundedly many $u$ for each $v$
in the maximal family. For any other start prepend a fixed entrance
to that state. This translates the prescribed disk isometrically and
preserves the left coset conclusion.
\end{proof}

In particular, at an active state with two distinct first returns
every nonempty loop projects to a hyperbolic in $A$. Its powers are
distinct paths, so the counting bound forces their first coordinates
to leave every compact set. This excludes elliptics and the preceding
minimum-displacement argument excludes parabolics. Activity passes
to predecessors. This argument gives no such control over inactive
successors.

\ifcombined\else
\chaprefs{bi:refs}

\fi

\fi

\ifdefined\ShortOnly\else
\ifdefined\LongOnly\setcounter{chapter}{1}\fi

\chapter{Nonautomaticity}\label{ch:auto}
\ifcombined\else\paperbyline\medskip\fi
\begin{theorem}\label{au:main}
Let $\G$ be a uniform lattice in $G=A\times B=\PSL\times\PSL$
with dense projections. Then $\G$ is not automatic.
\end{theorem}

Thurston conjectured nonautomaticity for the bidisk
\cite[Conjecture~11.19, p.~50]{Thu}. McCammond records the question
for cocompact irreducible lattices \cite[p.~13]{McC}.
Since $\G$ acts geometrically on the Euclidean product of two hyperbolic planes,
the theorem gives $\mathrm{CAT}(0)$ groups which are not automatic.
We use synchronous automaticity throughout.

\ass{Idea of the proof}
Comb the boundary of a large square in a flat. The projected disk covers
all but a boundary collar of the square, forcing many vertices to lie
close to the flat.
This gives a stationary process on paths through the automaton. Given
the state, the past is determined by a pair of ideal points, one in
each circle. Another pair determines the future.
Their joint law is equivalent to product angle on the product of two positive-measure sets.

Compare two paths with the same past and future angles. If they stay
a bounded distance apart throughout their past, they do so throughout
their future as well, almost surely. Indeed the pairs satisfying a fixed bound in
the past have finite measure and are invariant in one time direction.
Recurrence gives the other direction.

We use the normal form length to assign a relative time to the two
paths. It is computed from their past, yet it is unchanged when we move
both paths into their common future. Boundary contraction
then makes the relative time constant on each overlap where it is defined. There are only countably
many overlaps. We obtain a cocycle with values in a countable virtually
abelian group, with compatible descriptions from opposite ends of the
flat. A rigidity argument forces this cocycle to reduce to a finite group.
This contradicts the increase of reading time by one at every step.

\section{Preliminaries}\label{au:prelim}
Let $X,Y$ be the two hyperbolic planes of curvature $-1$, with
$o=(o_X,o_Y)$. Write $a(g),b(g)$ for the displacements of the basepoints
in $X,Y$ and put $m(g)=e^{-a(g)-b(g)}$. Use centered disk models and
write $\TT=\partial X\times\partial Y$ with product angular probability
$\sigma$. Angular assertions, inclusions and equalities of measurable
functions are understood modulo null sets. We may take common conull
sets for all finite paths and group translates, since these are countable
and the angular action is nonsingular.

Suppose $\G$ is automatic. We use the fellow traveller characterization
\cite[Theorem~2.3.5]{ECH}. Paths from $1$ to equal or adjacent endpoints
stay a bounded distance apart at equal times, waiting at the end of the
shorter word. Chaining gives a bound for endpoints at any fixed distance.
Use a regular language $\LL$ with uniqueness accepted by a trimmed
deterministic automaton. Indeed padded equality is regular by tracking
the bounded prefix difference, so shortlex selection is regular and
inherits right fellow travelling.

Write $\dg$ for a word metric, $\ell(h)$ for normal form length,
and $|w|$ for the letter length of an automaton path. Use $w$ also for
its group label. Between specified states the label determines the path.
Indeed adjoin a fixed entrance and accepting exit and use uniqueness and
determinism. In particular no nonempty loop represents $1$.

The function $\ell$ is Lipschitz. For adjacent endpoints the excess tail
stays in a fixed ball and cannot repeat a vertex at the same state,
so its length is bounded. We obtain
\begin{equation}\label{au:length}
 |w|\le C(1+a(w)+b(w)),\qquad
 \big|\ell(p)-|p|\big|\le C \quad\text{for prefixes }p .
\end{equation}
For the first bound complete any path $w$ to an accepted word by
adjoining bounded paths at both ends and use the orbit quasi-isometry.
For the second, a bounded accepting exit $z$ gives $\ell(pz)=|p|+|z|$
and $|\ell(pz)-\ell(p)|=O(1)$.

\ass{Counting}
Packing in unit shells of $a,b$ with integer lower ends $j,k$
gives $O(e^{j+k})$ elements. In angular intervals $I,J$ it gives
\[
              O\big((1+e^j|I|)(1+e^k|J|)\big).
\]
Indeed a fixed thickening enlarges the angles by $O(e^{-j}),O(e^{-k})$.
This also works for shells about other centers. Orbit multiplicities are
bounded. For loops at any fixed state,
\begin{equation}\label{au:level}
                  \sum_{|w|=n} m(w)\le1 .
\end{equation}
Indeed $m(uv)\ge m(u)m(v)$ by the triangle inequality. If the sum
were $S>1$, concatenating $k$ loops of length $n$ would give weight at
least $S^k$. The cuts are fixed and distinct concatenations have distinct
labels. Both displacements are $O(kn)$, so shell packing bounds the total
weight by $O((kn+1)^2)$, a contradiction. Between two states in the same
strongly connected component the analogous bound is $O(1)$ by closing up
with a fixed path.

\begin{lemma}[Strip estimate]\label{au:strip}
For paths between fixed states in the same strongly connected component
and each fixed $D$,
\[
        \sum_{\substack{|w|\le N\\\min(a(w),b(w))\le D}}m(w)=o(N).
\]
\end{lemma}
Section~\ref{au:stripproof} proves the estimate. It ensures that in the
averages below the paths with one bounded displacement have negligible
weight.

\ass{Change of angle}
For $g$ fixed, $m(gw)/m(w)$ extends as a function of $wo$ to the
angular Jacobian $J_g$ at $\TT$. In one disk this says
$\exp(d(o,x)-d(o,gx))\to |g'(\xi)|$ at $\xi$, by the disk formula.
Consequently replacing $wo$ by $gwo$ and $m(w)$ by $m(gw)$ in a
weak limit supported on $\TT$ takes a density $f$ to $f\circ g^{-1}$.
Singular parts stay singular.

\ass{Shadows}
We will use the following elementary estimate in either plane. If a
ray starts a bounded distance from the basepoint and passes a bounded
distance from $x$, its ideal endpoint lies within $O(e^{-d(o,x)})$
of $x$ in Euclidean disk coordinates. Indeed for a point $z$ farther
out on the ray,
\[
   d(o,x)+d(o,z)-d(x,z)\ge 2d(o,x)-O(1).
\]
Let $z$ tend to the ideal endpoint $\theta$ and use the disk distance
formula to get $|x-\theta|/(1+|x|)=O(e^{-d(o,x)})$. This confines
$\theta$ to an arc of angular size $O(e^{-d(o,x)})$, allowing the
whole circle at bounded distance.

\section{Locating a recurrent component}\label{au:sec:locate}
For a state $q$ write $P_q$ for the labels of paths from the initial
state to $q$. These paths are prefixes. We will find a state $q_0$,
fixed integers $L,L'$ and a subsequence with the following properties.
\begin{enumerate}
\item The measures
$\displaystyle N^{-2}\sum_{h\in P_{q_0},\ a(h),b(h)\le L' N}
m(h)\delta_{h^{-1}o}$ have a nonzero limit.
\item The measures
$\displaystyle N^{-1}\sum_{w:q_0\to q_0,\ |w|\le LN}m(w)\delta_{wo}$
have a limit with nonzero absolutely continuous part on $\TT$.
\end{enumerate}
All limits are taken on $\overline X\times\overline Y$. For the first
family apply shell packing to $h^{-1}$. The masses are bounded, and
bounded displacement in either factor contributes $O(1/N)$. Summing the
angular estimate gives mass at most $C(|I|+1/N)(|J|+1/N)$ in a pair of
angular intervals, so every limit has bounded density on $\TT$.
For the second family \eqref{au:level} bounds the masses and
Lemma~\ref{au:strip} puts every limit on $\TT$.

\ass{Filling a square}
Choose $g$ with normalized Haar measure in a relatively compact Borel
fundamental domain $Q$ for $\G\backslash G$. Let $\alpha_t,\beta_s$ be
one-parameter groups translating at unit speed along axes through the
basepoints. In the flat parametrized by $g(\alpha_t,\beta_s)o$, round
the $4N$ integer points on the boundary of $[N,2N]^2$ to lattice orbit
points at bounded distance. Choose the first element in a fixed
enumeration of $\G$ whose orbit point is nearest. Comb to these elements
from $1$, padding to $LN$ steps for a fixed integer $L$ by
\eqref{au:length}. This gives a grid on a cylinder with one end
collapsed. Consecutive rounded elements are a bounded word distance
apart, so right fellow travelling bounds the diameter of every cell.

Project the vertices to the two axes of the flat, record the signed
coordinates and interpolate linearly on triangles. The projected boundary
stays a bounded distance from the parametrized square boundary. Its winding
number is therefore one about every point of the square outside a fixed
boundary collar. The projected disk covers all these points.

Mark each cell at its earlier time on the first of its two paths in
cyclic order. Call a vertex good if each coordinate is within $D$ of
its axis. A cell with bad marked corner has projected area $O(e^{-D})$.
Indeed in one plane all its corners can be joined to the marked corner
by bounded segments staying at distance $\ge D-O(1)$ from the axis.
The longitudinal spread is $O(e^{-D})$ by the Fermi metric
$dr^2+\cosh^2(r)\,dt^2$, and the spread in the other plane is bounded.

Choose $D$ large enough that the bad cells among the $4LN^2$ cells
cover less than a quarter of the square. Discard these and all cells
in which at least one path waits. If both wait the projected area is
zero. Only $O(N)$ cells have one path waiting and the other moving,
by the bounded length difference for neighboring paths.
On each path for each state discard cells marked at the last
$\lceil\epsilon N\rceil$ good visits to that state before padding.
Each visit marks at most one cell, so the area lost in this last step
is $O(\epsilon N^2+N)$. Choose $\epsilon>0$ small and then $N$ large.
At least half the square remains covered. Each surviving marked corner
has at least $\epsilon N$ later good visits to its state on the same
path. We still count those visits even though their cells were discarded.

\ass{Sampling a target}
Choose $(t,s)$ uniformly in the square independently of $g$.
When possible select a remaining cell covering the target, by a fixed
tie rule. For some state $q_0$ and a subsequence the event $E_N$ that
the selected corner has state $q_0$ has probability at least $c_0>0$.
Restrict to $E_N$ without renormalizing. If $p$ is the selected prefix,
then
\[
                 h=p^{-1}g(\alpha_t,\beta_s)
\]
lies in a fixed compact set, by goodness and bounded cell diameter.
For fixed $p$, the target coordinates differ from $a(p),b(p)$ by
bounded amounts, as $g$ has bounded range. Thus the target lies in
a fixed-size box depending only on $p$. Also the two positive ideal
endpoints of the axes of $g$ lie in shadows of $po$ of angular sizes
$O(e^{-a(p)}),O(e^{-b(p)})$. Their joint density is bounded since
the endpoint map is a smooth submersion on a neighborhood of $\overline Q$.
By independence of frame and target,
\[
       \Pr(E_N,\ p\text{ selected})\le C m(p)/N^2 .
\]
All these prefixes satisfy $a(p),b(p)\le L' N$ for fixed $L'$ sufficiently
large. Summing gives a lower bound $c_0/C$ for the first family's mass.

\ass{Sampling returns}
The restricted law of $h$ has bounded Haar density despite the selection.
Indeed for fixed $t,s$ and any measurable $U$, the selected term is
bounded by the whole sum in
\[
       \sum_{p\in\G}\int_Q\one_U(p^{-1}g(\alpha_t,\beta_s))\,dg
                       =\vol(U),
\]
where $\vol(Q)=1$. This uses a single selected term even when several
cells have the same prefix. On the compact range of $h$ the four maps
to signed pairs of ideal endpoints are smooth submersions, so each
pushforward has bounded density on $\TT$.

Each later good visit to $q_0$ gives a distinct loop $w$ with $wo$
a bounded distance from the flat of $h$. Choose a pair $\theta_w$ of
its ideal endpoints in the shadows of $wo$, taking the sign separately
in each plane. A given $w$ occurs at most once per sample, and its
probability of occurring is at most $Cm(w)$ by the four density bounds.
Put
\[
 \lambda_N=\frac1N\sum_{\substack{w:q_0\to q_0\\ |w|\le LN}}m(w)\delta_{wo},
 \qquad
 \rho_N=\frac1N\E\!\left[\one_{E_N}
              \sum_{\text{later good returns }w}\delta_{\theta_w}\right].
\]
Then $\|\rho_N\|\ge c_0\epsilon$ and $\rho_N\le C\sigma$, since
each sample uses at most $LN+1$ pairs chosen from the four.
For returns with $\min(a(w),b(w))>R$, the disk coordinates of $wo$
and $\theta_w$ differ by at most $Ce^{-R}$. The other returns contribute
$o_R(1)$ to the mass of $\rho_N$ by the occurrence bound and
Lemma~\ref{au:strip}, with $R$ fixed as $N\to\infty$. Thus for a
nonnegative continuous function $\phi$ on the compactification with
modulus of continuity $\omega_\phi$,
\[
 \rho_N(\phi)\le C\lambda_N(\phi)+(L+1)\omega_\phi(Ce^{-R})
                         +\|\phi\|_\infty\,o_R(1).
\]
Take simultaneous weak limits and then let $R\to\infty$. We have
$0\ne\rho\ll\sigma$ and $\rho\le C\lambda$, so $\lambda$ has a nonzero
absolutely continuous part. This proves both assertions.

\section{The stationary shift}\label{au:sec:shift}
Work in the strongly connected component of $q_0$. Take simultaneous
subsequential limits as above, using all entrances to $q$ in the first
sum and all paths from $q$ to $q_0$ in the second. Denote the densities
of the absolutely continuous parts by $F_q(\xi)$ and $f_q(\eta)$,
respectively. The entrance limit is entirely absolutely continuous.
For internal edges labelled $u$, splitting off the last or first edge gives
\begin{equation}\label{au:split}
 F_r(\xi)\ \ge\ \sum_{q\xrightarrow{u}r}F_q(u\xi),
 \qquad
 f_q(\eta)=\sum_{q\xrightarrow{u}r} f_r(u^{-1}\eta).
\end{equation}
Indeed appending $u$ to an entrance $p$ replaces $p^{-1}o$ by
$u^{-1}p^{-1}o$, so its density becomes $F_q(u\xi)$ by the change of
angle rule. The bounded change in the box cutoff costs $O(1/N)$
by packing. The inequality allows entrances from outside the component.
Every path from $q$ to $q_0$ stays in the component. Prepending $u$
to a path from $r$ to $q_0$ gives the density $f_r(u^{-1}\eta)$, with
singular parts remaining singular. One length level costs $O(1/N)$
by \eqref{au:level} and closing up, and the empty path contributes
at most $1/N$. Both densities are nonzero at every state by connectivity.
Write $U_q=\{F_q>0\}$ and $V_q=\{f_q>0\}$.

\ass{A finite measure}
Use the $G$-invariant measure on pairs of angles
\[
       d\Lambda(\xi,\eta)=
       \frac{d\sigma(\xi)d\sigma(\eta)}
       {|\xi_A-\eta_A|^2\,|\xi_B-\eta_B|^2}.
\]
Invariance follows from the chord formula for a disk automorphism.
The measure on triples $(q,\xi,\eta)$ given at each state by
\begin{equation}\label{au:stationary}
             F_q(\xi) f_q(\eta)\,d\Lambda(\xi,\eta)
\end{equation}
is nonzero. To see finiteness, in each disk put
$K(x,y)=\exp(d(o,x)+d(o,y)-d(x,y))$. By the disk formula,
$K$ tends to $4/|\xi-\eta|^2$ at distinct ideal points and to infinity
on the boundary diagonal. Each truncation $\min(K,H)$ extends
continuously to the product of closed disks.

At $p^{-1}o,wo$ the product of the two kernels cancels the two
separate weights, leaving $m(pw)$. Thus the integral of the product
against the two approximating measures is
\[
       N^{-3}\sum_{\substack{p\in P_q,\ a(p),b(p)\le L' N\\
                         w:q\to q_0,\ |w|\le LN}}m(pw)=O(1).
\]
Indeed each concatenation has both displacements $O(N)$, giving
$O(N^2)$ total weight for the distinct labels by packing. Each label
determines a unique path from the initial state to $q_0$ and this path
admits only $O(N)$ cuts by \eqref{au:length}. The bound persists for
the truncated kernels on passing to the product of the weak limits.
Retain the absolutely continuous parts and let $H\to\infty$.
By monotone convergence the resulting integral, equal to $16$ times
the mass in \eqref{au:stationary} at $q$, is finite.

\ass{Determinism in both directions}
Normalize \eqref{au:stationary} to a probability $\pi$. Choose an outgoing
edge $q\xrightarrow{u}r$ with probability $f_r(u^{-1}\eta)/f_q(\eta)$
and go to $(r,\xi',\eta')=(r,u^{-1}\xi,u^{-1}\eta)$. By invariance of
$\Lambda$, the density contributed by this edge in the new coordinates
relative to $\Lambda$ is $F_q(u\xi')f_r(\eta')$, up to the common
normalization. Sum over incoming edges and use \eqref{au:split}.
The image measure is dominated by $\pi$ and has the same mass, so
the process is stationary. Since $V_r$ has positive measure, the
incoming inequality in \eqref{au:split} is equality almost everywhere.

Along a step $F$ can only increase and $f$ can only decrease by
\eqref{au:split}. Each has unchanged distribution, so both are unchanged
almost surely, as one sees by applying a bounded strictly increasing
function and taking expectations. Thus the chosen forward probability
is one. The reverse probability $F_q(u\xi')/F_r(\xi')$ is likewise
one on the edge used.

We have an invertible measure preserving shift $T$. The entire past
is determined by $q,\xi$ and the future by $q,\eta$. The law at $q$
is equivalent to product angle on $U_q\times V_q$. The edge maps
therefore give the partitions
\begin{equation}\label{au:partition}
 U_r=\bigsqcup_{q\xrightarrow{u}r}u^{-1}U_q,\qquad
 V_q=\bigsqcup_{q\xrightarrow{u}r}u V_r .
\end{equation}

\begin{lemma}\label{au:exhaust}
Write $T^n(q,\xi,\eta)=(q_n,w_n^{-1}\xi,w_n^{-1}\eta)$, where $w_n$
is the product of the first $n$ future labels.
\begin{enumerate}
\item Sample $(q,\eta)$ from the stationary marginal and draw two
past angles independently from the conditional law. After $n$ steps
their images approach each other in probability when $n$ is independent
and uniform in $\{1,\ldots,N\}$ and $N\to\infty$.
\item Each $F_q$ and $f_q$ is constant on its positivity set.
\item For almost every $\eta\in V_q$ the increasing sets $w_n U_{q_n}$
exhaust $\TT$ up to a null set.
\end{enumerate}
The time-reversed assertions hold as well.
\end{lemma}

\begin{proof}
\emph{Escape in both planes.}
Take $n=n_N$ independent and uniform in $\{1,\ldots,N\}$. Write
$\pi=h\mu_0$, where $\mu_0$ is counting on states times
$\sigma\otimes\sigma$. Let $A_\delta$ be the event that in at least
one circle the two ideal points are less than $\delta$ apart.
Excluding this event at times $0,n$ costs at most $2\pi(A_\delta)$.

On the remaining event, for fixed $w_n=w$ the angular volume of the
allowed pairs is $O_\delta(m(w))$. In each plane the line between the
initial ideal points passes within $O_\delta(1)$ of the basepoint
by separation at time $0$, and of its image under $w$ by separation
at time $n$. One of the two ideal points lies in the corresponding
shadow of $wo$. The choice of end can differ in the two planes.
Truncate the initial density at $H$ and average over the times to get
\[
\begin{split}
 \Pr\big(\min(a(w_n),b(w_n))\le R\big)
 &\le 2\pi(A_\delta)+\int_{\{h>H\}}h\,d\mu_0\\
 &\quad+\frac{HC_\delta}{N}
 \sum_{q,r}\ \sum_{\substack{w:q\to r,\ |w|\le N\\ \min(a(w),b(w))\le R}}m(w).
\end{split}
\]
Let $N\to\infty$ using Lemma~\ref{au:strip}, then $H\to\infty$ and
$\delta\downarrow0$. Thus $\min(a(w_n),b(w_n))\to\infty$ in probability.

\ass{Contraction}
In either plane choose an arbitrary direction if the displacement is zero.
Outside arcs of radius $\delta$ about the directions of $w_n o$,
the maps $w_n^{-1}$ have image diameters at most $C_\delta e^{-a(w_n)}$
and $C_\delta e^{-b(w_n)}$ in the respective circles. This follows
by writing a disk translation in tangent half-angle coordinates, where
it is multiplication by the exponential of minus the distance.
For fixed $n$ the word depends only on $q,\eta$. Given these data, each coordinate
law of $\xi$ is nonatomic, so the largest mass of an arc of radius
$\delta$ tends to zero as $\delta\downarrow0$. The same holds in mean
by dominated convergence, uniformly over the choice of centers and
times. Together with escape this proves (1).

Each of the two terminal samples has law $\pi$. By Lusin's theorem,
$F$ is uniformly continuous on a compact set of arbitrarily large
probability. Thus the difference of the two terminal $F$ values tends to
zero in probability. By invariance this is the original difference, so
the initial values agree almost surely. The conditional past law is
equivalent to angular measure on all of $U_q$ for almost every $\eta\in V_q$.
Hence $F_q$ is constant on $U_q$. In reverse time the word is the inverse
of a forward path with the states interchanged. Its displacements are
unchanged, so the same argument gives constancy of $f_q$ on $V_q$.

\ass{Exhaustion}
Take an independent uniform $\zeta\in\TT$. When $\xi$ and $\zeta$
avoid the exceptional arcs, $w_n^{-1}\zeta$ lies in the rectangle
$Q_n$ about $\xi_n=w_n^{-1}\xi$ of radii
$C_\delta e^{-a(w_n)}, C_\delta e^{-b(w_n)}$. Given the sample and $n$,
$w_n^{-1}\zeta$ has density at most $e^{a(w_n)+b(w_n)}$.
Thus the conditional probability of missing $U_{q_n}$ \emph{and} avoiding
the arcs is bounded by
\[
 e^{a(w_n)+b(w_n)}\sigma(Q_n\setminus U_{q_n})
 \le C'_\delta\,\frac{\sigma(Q_n\setminus U_{q_n})}{\sigma(Q_n)}.
\]
Almost every point of $U_r$ is a density point for axis-parallel
rectangles of arbitrary eccentricity. For indicators this follows
by bounding the rectangular maximal operator by two successive
one-dimensional maximal operators in $L^2$ and approximating by
continuous functions. At such a point the supremum of the missing
fraction over all centered rectangles with both radii at most $t$
tends to zero as $t\downarrow0$. Since $(q_n,\xi_n)$ has fixed law
and both radii tend to zero in probability for fixed $\delta$, the
displayed fraction tends to zero in probability and hence in mean.
Letting $\delta\downarrow0$ gives $\Pr(\zeta\notin w_nU_{q_n})\to0$
at uniform times. By \eqref{au:partition} these sets increase along
each future. Their union therefore has full measure almost surely,
which proves (3). The same proof applies in reverse time.
\end{proof}

\section{Comparing paths}\label{au:compare}
A \emph{marker} $M=(p,q)$ specifies a vertex $p\in\G$ and a state in
our component. Put $U_M=pU_q$ and $V_M=pV_q$. For $\xi\in U_M$
read the past with angle $p^{-1}\xi$, and for $\eta\in V_M$ read the
future with angle $p^{-1}\eta$. Thus a compatible pair $(\xi,\eta)$
gives a path $(M_i)_{i\in\Z}$ with $M_0=M$, stepping from $(p,q)$ to
$(pu,r)$ along an edge $q\xrightarrow{u}r$. Write $p_i(M)$ for its
group vertices. The absolute angles stay fixed as the marker moves.
By Lemma~\ref{au:exhaust}, for almost every admissible future angle the
sets $U_{M_n}$ increase to full measure. Likewise $V_{M_{-n}}$ increase
to full measure for almost every admissible past angle.

For markers $M,N$ define
\[
 K^-_\xi(M,N)=\sup_{n\ge0}\dg(p_{-n}(M),p_{-n}(N)),\qquad
 K^+_\eta(M,N)=\sup_{n\ge0}\dg(p_n(M),p_n(N))
\]
on $U_M\cap U_N$ and $V_M\cap V_N$, respectively. Finite distance
defines equivalence relations on the available markers. Write
$\ii(\xi),\jj(\eta)$ for the past and future class sets. These relations
are measurable by countability and equivariant for left translation.

\needspace{8\baselineskip}
\begin{lemma}\label{au:pairs}
On each positive-measure overlap
$(U_M\cap U_N)\times(V_M\cap V_N)$ we have almost everywhere
\[
               K^-_\xi(M,N)=K^+_\eta(M,N)=K_{M,N}
\]
for a constant possibly equal to infinity. For almost every pair
$(\xi,\eta)$ the common markers give a bijection
$\ii(\xi)\longrightarrow\jj(\eta)$.
\end{lemma}

\begin{proof}
Take ordered pairs of compatible markers modulo simultaneous left
translation. Write them uniquely as $(1,q),(d,r)$, translating the
angles too. For each $q,d,r$ take $\Lambda$ on
\[
                (U_q\cap dU_r)\times(V_q\cap dV_r).
\]
Sum these measures, allowing infinite total mass. Advancing both markers
and normalizing again gives the pair shift $S$. For labels $u,v$ it
advances the states and sends
\[
 (d,\xi,\eta)\longmapsto (d',\xi',\eta')=(u^{-1}dv,u^{-1}\xi,u^{-1}\eta).
\]
The incoming partitions in \eqref{au:partition} recover $u,v$ from the
new states and $\xi',(d')^{-1}\xi'$, then $d=u d'v^{-1}$. Thus $S$
is invertible modulo null sets. On each piece with given edges, the
common change of angles preserves $\Lambda$, so $S$ preserves the sum.

For an integer $K\ge0$ consider the \emph{entire} set
\[
 E_K=\{(q,d,r,\xi,\eta):K^-_\xi((1,q),(d,r))\le K\}.
\]
It has finite measure. Indeed $d$ lies in the word ball of radius $K$,
and each summand has mass at most $\Lambda(U_q\times V_q)<\infty$
by \eqref{au:stationary}, since both densities are positive constants
on their respective sets by Lemma~\ref{au:exhaust}.
Stepping backwards drops the present pair from the past. Thus
$S^{-1}E_K\subset E_K$, and finiteness gives equality modulo null sets.
Intersecting over all iterates, the same bound holds at all times.
Reversing time gives the converse. Intersect over $K$ to get equality
of the two suprema, including when both are infinite. On each overlap
$\Lambda$ is equivalent to product angle. Since one supremum depends
only on $\xi$ and the other only on $\eta$, Fubini gives constancy.

To see that every past class has a common marker, fix a marker $M$
and an admissible past angle $\xi$. Moving $M$ back any fixed number
of steps preserves its past class, since the step lengths are bounded.
For almost every such $\xi$ the sets $V_{M_{-n}}$ increase to full
measure. Hence for almost every $\eta$ some $M_{-n}$ is available at
both angles. Moving forwards gives the corresponding assertion for
future classes. Fubini and countability give both assertions for all
markers simultaneously at almost every pair. By equality of the suprema,
two common markers represent the same past class exactly when they
represent the same future class. This proves the bijection.
\end{proof}

\section{Relative time}\label{au:sec:clock}
We first bound the number of past classes by a constant valid at almost every angle. We then assign a relative time to two markers in a class.
It increases by one when the second marker advances. Both facts come from sampling actual normal forms.

\ass{Sampling endpoints}
For $h\in\G$ let $R_h$ be the reversed normal path from $h$ to $1$,
translated by $h^{-1}$ to start at $1$, and padded at its end. Put
\[
                  H_h(p)=\ell(hp)-\ell(h).
\]
Keep the entire array $\omega_h=(R_{hs},H_{hs})_{s\in\G}$.
Let $\Omega$ be the closure of these arrays in the topology of pointwise
convergence. It is compact metrizable. At each
time the possible vertices lie in a finite ball, and $H_h$ is uniformly
Lipschitz with $H_h(1)=0$. Take a further subsequential limit
\[
   \frac1{N^2}\sum_{\substack{h\in\G\\a(h),b(h)\le L' N}}
             m(h)\,\delta_{(h^{-1}o,\omega_h)}
       \ \longrightarrow\ d\sigma(\xi)\,d\nu_\xi(\omega).
\]
The cutoff $L'$ is as in Section~\ref{au:sec:locate}.
By shell packing the angular marginal is supported on $\TT$ and has
bounded density with respect to $\sigma$. We disintegrate with respect
to $\sigma$, absorbing this density into $\nu_\xi$. Thus $\nu_\xi$ is a
finite measure on $\Omega$ with uniformly bounded mass.

The map $(S_\gamma\omega)(s)=\omega(\gamma^{-1}s)$ satisfies
$\omega_{h\gamma^{-1}}=S_\gamma\omega_h$. Hence
\begin{equation}\label{au:equiv}
                  \nu_{\gamma\xi}=(S_\gamma)_*\nu_\xi .
\end{equation}
Indeed replacing $h$ by $h\gamma^{-1}$ moves each side of the cutoff
box by at most a constant. The resulting boundary bands have weight
$O_\gamma(N)$ by packing, hence cost $O_\gamma(1/N)$ after normalization.
The new angular variable is $\gamma h^{-1}o$, and the ratio
$m(h\gamma^{-1})/m(h)$ tends to $J_\gamma(\xi)$ as $h^{-1}o\to\xi$.
This cancels the change of angle. Uniqueness of disintegration gives
\eqref{au:equiv} simultaneously for the countably many $\gamma$.

Write $R,H$ for the entries at $1$. Under $S_\gamma$,
\begin{equation}\label{au:transferH}
 H'(p)=H(\gamma^{-1}p)-H(\gamma^{-1}),\qquad
                  \sup_i\dg(R'_i,\gamma R_i)\le C_\gamma .
\end{equation}
The second assertion uses right fellow travelling for the normal forms
of $h$ and $h\gamma^{-1}$. The difference of lengths is bounded, so we
may synchronize them from their ends. Both assertions pass to the limit.
Also, for $\nu_\xi$-almost every array,
\begin{equation}\label{au:calibrate}
                        |H(R_i)+i|\le C\qquad(i\ge0).
\end{equation}
For fixed $i$ and $\ell(h)\ge i$, the vertex $hR_h(i)$ is the prefix
obtained by deleting $i$ letters. Apply \eqref{au:length} to this prefix.
The finitely many shorter words have vanishing normalized mass.
The bound at time $i$ is a closed condition in $\Omega$, since $R_i$
ranges over a finite set. Pass to the limit and then intersect over $i$.

\begin{lemma}\label{au:classes}
For almost every $\xi$ each class in $\ii(\xi)$ has positive
$\nu_\xi$-mass, bounded below independently of the class and angle.
Here we count arrays whose $R$ stays a bounded distance from a
representative past.
\end{lemma}
\begin{proof}
For $\xi\in U_M$ put
\[
 A_\xi(M)=\{\omega\in\Omega:
             \sup_{j\ge0}\dg(R_j,p_{-j}(M))<\infty\}.
\]
This is a measurable condition on $(\xi,\omega)$, since it is a countable
union over bounds of countable intersections of measurable conditions.
It depends only on the past class of $M$.

\ass{Restricting to entrances}
First take $M=(1,q)$. Restrict the sum defining the limit to $h\in P_q$.
Along with the array $\omega_h$ record the entrance to $q$ with label
$h$, read backwards from its endpoint and translated by $h^{-1}$.
Record its vertices, states and edges, using a padding symbol at the end
and repeating the last vertex. This extra path coordinate has compact
closure, since at each time it has finitely many possible values.
Take a joint subsequential limit, simultaneously for all $q$.

Disintegrate this restricted limit over the same angular measure
$d\sigma(\xi)$, writing $\widehat\nu^q_\xi$ for the measure on arrays
and recorded paths, and $\nu^q_\xi$ for its projection on arrays. Then
\[
      \nu^q_\xi\le\nu_\xi,\qquad \nu^q_\xi(\Omega)=F_q(\xi)
                      \quad\text{for almost every }\xi .
\]
Indeed, after forgetting the recorded path we have domination by the
unrestricted measure before taking limits, hence also after taking
limits. Test the resulting inequality on products of arbitrary angular
sets with members of a countable generating algebra for $\Omega$.
Outside one null set the inequalities hold on this algebra, hence on
all Borel sets by the monotone class theorem. The mass identity follows
from the definition of the entrance density $F_q$.

\ass{Identifying the recorded past}
For a fixed internal path $u:r\to q$ of length $j$, the event that the
entrance ends in $u$ is a cylinder in the reversed recording. Its
$\widehat\nu^q_\xi$-mass is $F_r(u\xi)$. Indeed the entrance is the
concatenation of an entrance to $r$ and $u$, and the cutoff and Jacobian
calculation is the one in \eqref{au:split}. The cylinder is both open
and closed in the recording space. Iterating the incoming equality gives
\[
       \sum_{\substack{u:r\to q\ \mathrm{internal}\\ |u|=j}}
                     F_r(u\xi)=F_q(\xi).
\]
Thus no mass is lost to outside predecessors or padding at depth $j$.
On $U_q$ exactly one term is positive by \eqref{au:partition}.
Intersecting these full-mass conditions over all $j$, the recorded
vertices are $p_{-j}(M)$ for every $j$ almost surely in this fiber.

\ass{Comparing the two reversed paths}
Append a fixed accepting exit $z$ from $q$. The normal form for $hz$
is precisely the entrance followed by $z$. Compare it with the normal
form for $h$ by right fellow travelling and translate both by $h^{-1}$.
The entrance length differs from $\ell(h)$ by $O(1)$ by \eqref{au:length}.
Synchronizing backwards from the end of the entrance and the end of the
normal form for $h$ therefore costs only a bounded shift, also after
padding. Hence $R_h$ and the recorded reversed entrance stay within a
fixed distance at all times, uniformly in $h$.

This last condition is closed in the joint path and array coordinates,
being an intersection of finite-time conditions with a fixed bound.
It survives passage to the joint limit. Using the identification of
the recorded past \emph{after} disintegration, we obtain
\[
 \nu_\xi(A_\xi((1,q)))\ \ge\ \nu^q_\xi(A_\xi((1,q)))
      =F_q(\xi) \qquad\text{for almost every }\xi\in U_q .
\]
In particular no continuity of the past as a function of the angle
is required. By \eqref{au:transferH}, $S_\gamma$ carries $A_\xi(M)$
onto $A_{\gamma\xi}(\gamma M)$ modulo null sets. The distance bound
may change with $\gamma$, but its finiteness is preserved.
Equation~\eqref{au:equiv} therefore gives the same mass bound for every
translate of $(1,q)$. Take the minimum of the finitely many positive
constants $F_q|_{U_q}$ from Lemma~\ref{au:exhaust}.
\end{proof}

Distinct classes give disjoint events, so the uniform upper bound on
$\nu_\xi(\Omega)$ bounds the number of classes. By Lemma~\ref{au:pairs},
$\#\ii(\xi)=\#\jj(\eta)$ for almost every pair $(\xi,\eta)$. Fubini
makes both numbers a single constant $k$, positive since each $U_q$
has positive measure.

\ass{A difference of times}
Fix a past class $i$ at $\xi$. Restrict $\nu_\xi$ to $A_\xi(M)$ for
any $M$ in this class and normalize to a probability, with expectation
$\E_i$. For such a marker put
\[
        b_H(M)=\limsup_{j\to\infty}\big(H(p_{-j}(M))+j\big).
\]
This is finite almost surely. Indeed, if $C_0$ bounds the Lipschitz
constants, \eqref{au:calibrate} gives
\[
 |H(p_{-j}(M))+j|\le C+C_0\sup_{t\ge0}\dg(R_t,p_{-t}(M)).
\]
The right side depends on the array. We need no integrability of this
bound. For $M,N$ in $i$ the difference satisfies
\[
  |b_H(N)-b_H(M)|\le C_0 K^-_\xi(M,N),
\]
by comparing the two sequences term by term. The bound is uniform over
the conditioning event, so we may define
\[
       d^-_\xi(M,N)=\E_i\big[b_H(N)-b_H(M)\big].
\]
These differences are measurable and additive on triples in one class.
They are equivariant since \eqref{au:equiv}--\eqref{au:transferH}
transport the conditioning event and subtract the same $H(\gamma^{-1})$
from both values of $b_H$.

Let $M,N$ belong to the same past class at $\xi$. Suppose $M_1,N_1$
have $M,N$ as their respective immediate predecessors at $\xi$.
No common future is required. Then
\begin{equation}\label{au:unit}
       b_H(M_1)=b_H(M)+1,\qquad
       d^-_\xi(M,M_1)=1,\qquad
       d^-_\xi(M_1,N_1)=d^-_\xi(M,N).
\end{equation}
Indeed $p_{-j}(M_1)=p_{-(j-1)}(M)$ for $j\ge1$, so the limsup
increases by one. Since steps have bounded length, $M_1$ stays in
the past class of $M$, and likewise for $N_1$. All four markers thus
use the same conditioning event.

\begin{lemma}\label{au:offset}
There are equivariant additive differences $d^+_\eta$ within future
classes. They agree with $d^-_\xi$ on common markers in corresponding
classes for almost every pair. All the differences on both sides take
values in one countable subgroup of $\R$.
\end{lemma}
\begin{proof}
\emph{Constancy on overlaps.}
Let $M=(1,q)$ and $N=(d,r)$. Suppose $U=U_M\cap U_N$ and
$V=V_M\cap V_N$ have positive measure and $K=K_{M,N}<\infty$
in Lemma~\ref{au:pairs}. We claim that $d^-_\xi(M,N)$ is constant
almost everywhere on $U$.

Keep the future fixed and vary the past. The relative position of the
markers can change as they advance, but it has only finitely many
possibilities. Record the corresponding time differences in the vector
\[
 \Phi_K(s,\zeta)=
 \bigl(d^-_\zeta((1,s),(g,t))\bigr)_{\dg(1,g)\le K,\ t\ \mathrm{a\ state}},
\]
putting zero wherever the difference is undefined.

Run the experiment of Lemma~\ref{au:exhaust}(1) under the full stationary
law, with random initial state $s$, future angle $\eta$ and two past
angles $\xi,\xi'$. At the independent uniform times of that lemma,
\[
 \Delta_n=\|\Phi_K(s_n,\xi_n)-\Phi_K(s_n,\xi'_n)\|_\infty
                    \longrightarrow 0\quad\text{in probability}.
\]
Indeed the two past angles approach each other in probability.
Both terminal samples have the stationary law, and by Lusin's theorem
$\Phi_K$ is uniformly continuous on a compact set of arbitrarily large probability.

Only now restrict attention to the event
$A=\{s=q,\ \xi,\xi'\in U,\ \eta\in V\}$.
The two forward paths $M_n=(w_n,s_n)$ and $N_n=(v_n,r_n)$ are
the same for both choices of past, since their steps depend only on
the future. By Lemma~\ref{au:pairs}, $\dg(w_n,v_n)\le K$ for all $n$.
By \eqref{au:unit} and translation by $w_n^{-1}$,
\[
 d^-_\xi(M,N)=d^-_\xi(M_n,N_n)
             =d^-_{\xi_n}\bigl((1,s_n),(w_n^{-1}v_n,r_n)\bigr),
 \qquad \xi_n=w_n^{-1}\xi .
\]
The same holds for $\xi'$. Thus on $A$ the two initial differences
occupy the \emph{same coordinate} of the two terminal vectors. Hence
for every $\epsilon>0$,
\[
 \Pr\bigl(A\cap\{|d^-_\xi(M,N)-d^-_{\xi'}(M,N)|>\epsilon\}\bigr)
 \le \Pr(\Delta_n>\epsilon)\longrightarrow 0 .
\]
The left side is fixed. No invariance of $A$ is needed.
By \eqref{au:stationary} and conditional independence the law on $A$
is equivalent to product angle on $U^2\times V$. The claim follows by
Fubini. Write $c(M,N)$ for the constant. Equivariance gives the claim
for arbitrary first vertices.

\ass{Reading from the future}
On each side discard all null pair intersections and the exceptional
angles for exhaustion. On positive overlaps discard also the exceptions
to $K^-_\xi=K_{M,N}$ and $K^+_\eta=K_{M,N}$ in their respective variables,
and to $d^-_\xi(M,N)=c(M,N)$ when the bound is finite. Countability
allows this for all markers and translates at once.

For future-equivalent $M,N$ at $\eta$ put
\[
 d^+_\eta(M,N)=\text{the eventual value of }c(M_n,N_n).
\]
Indeed the advanced future sets both contain $\eta$ and the future
distance stays bounded. The past sets increase to full measure, so
eventually their intersection has positive measure. Thus the constant
exists by Lemma~\ref{au:pairs}. Once it exists it persists. Every later
past intersection contains this one, and on it the next markers have
the prescribed predecessors by \eqref{au:partition}. Hence
\eqref{au:unit} preserves the difference.

This rule is measurable and equivariant. For a triple take a common
late time and use additivity at a single generic angle in the three
past sets. On common markers the constant is available at time zero.
Finally, move a past-equivalent pair back $n$ steps until their future
sets overlap in positive measure. Advancing again preserves the difference
by \eqref{au:unit}, even without a common future. Thus
$d^-_\xi(M,N)=c(M_{-n},N_{-n})$. The countably many constants generate
the required subgroup.
\end{proof}

\section{Two boundary cocycles}\label{au:cocycles}
Let $D<\R$ be this countable additive group, given the discrete topology.
Let $\mathcal H=D^k\rtimes\mathfrak S_k$ act on $k$ copies of $D$ by translations
and permutations. This topology is important even when $D$ is dense in $\R$.

Enumerate the classes measurably on each side by first occurrence in a
fixed enumeration of all markers. In each class choose the first marker
$M_*$ as origin. Give a marker $M$ coordinate
$d^-_\xi(M_*,M)$ on the copy indexed by its class, and do the same
on the future side. Write these coordinates, including the index, as
$z^-_\xi(M),z^+_\eta(M)$. Translation of markers preserves differences.
Thus there are unique measurable maps into $\mathcal H$ with
\[
    z^-_{\gamma\xi}(\gamma M)=c^-(\gamma,\xi)z^-_\xi(M),
       \qquad
    z^+_{\gamma\eta}(\gamma M)=c^+(\gamma,\eta)z^+_\eta(M).
\]
Indeed $\gamma$ sends the class of $M$ over $\xi$ to the class of
$\gamma M$ over $\gamma\xi$, and one marker fixes the translation on
each copy. The same holds for future classes. Uniqueness gives the left
cocycle law $c(\gamma\delta,\xi)=c(\gamma,\delta\xi)c(\delta,\xi)$.

By Lemmas~\ref{au:pairs} and~\ref{au:offset} there is a measurable
$J(\xi,\eta)\in \mathcal H$ sending the past coordinate of every common marker
to its future coordinate. The class bijection fixes the permutation. In each class take the
first common marker in our enumeration to determine the translation.
Agreement of the two differences makes this independent of the choice.
Applying both sides to one common marker in each class gives
\begin{equation}\label{au:join}
       J(\gamma\xi,\gamma\eta)c^-(\gamma,\xi)
             =c^+(\gamma,\eta)J(\xi,\eta).
\end{equation}

\begin{proposition}\label{au:rigid}
Suppose two measurable $\G$-cocycles on $\TT$ with values in the
countable discrete group $\mathcal H=D^k\rtimes\mathfrak S_k$ satisfy
\eqref{au:join} with measurable $J$ for almost all pairs. Then some measurable
$b:\TT\to\mathcal H$ and finite subgroup $F<\mathcal H$ satisfy
\[
 b(\gamma\xi)c^-(\gamma,\xi)b(\xi)^{-1}\in F
 \quad\text{for all $\gamma$ and almost every $\xi$.}
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{au:main} from Proposition~\ref{au:rigid}]
Replace $z^-_\xi$ by $\widetilde z^-_\xi=b(\xi)z^-_\xi$.
This preserves differences within classes and makes the past cocycle
take values in $F$. Write $t(q,\xi)$ for the numerical coordinate of
$\widetilde z^-_\xi((1,q))$. In the stationary process advance
$M=(1,q)$ by $n$ steps to $(w_n,q_n)$. At the fixed absolute past
angle $\xi$ the new marker is in the same class and has numerical
coordinate $t(q,\xi)+n$ by \eqref{au:unit}.

Now translate by $w_n^{-1}$. The new coordinate is obtained by an
element of $F$. Since $F$ is finite, its translations are uniformly
bounded even when it changes the copy of $D$. Consequently
\[
        \big|t(q_n,w_n^{-1}\xi)-t(q,\xi)-n\big|\le C_F .
\]
The random group element $w_n^{-1}$ causes no exceptional-set issue
because $\G$ is countable. By stationarity the two values of $t$ have
the same fixed distribution. A bounded interval of mass greater than
$3/4$ must contain both values with probability greater than $1/2$.
This is impossible for $n$ larger than its length plus $C_F$.
\end{proof}

\section{Rigidity for opposite boundary cocycles}\label{au:opposite}
\begin{proof}[Proof of Proposition~\ref{au:rigid}]
Let $Z=\G\backslash G$ with Haar probability, and fix a Borel section
$s:Z\to G$. Identify the two boundary circles with projective lines.
The stabilizers $P,P'$ of $\xi_0=(\infty,\infty)$ and $\eta_0=(0,0)$
are the products of the upper and lower triangular groups, respectively.
They intersect in the product $A_0$ of the diagonal groups.

\ass{Lifting the two triangular actions}
For $p\in P$ write $s(x)p=\gamma s(xp)$ and set
\[
               C(x,p)=c^-(\gamma,s(xp)\xi_0).
\]
This is a right cocycle, $C(x,pq)=C(x,p)C(xp,q)$, giving the
measure-preserving right action $(x,h)p=(xp,hC(x,p))$ on
$Z\times\mathcal H$ with counting measure on $\mathcal H$.
The same formula with $\eta_0,c^+$ gives $C'$ on $P'$. We use Borel
representatives and work in the group of measure-preserving
transformations modulo null sets, writing products in the order of
a right action. For each fixed pair of group elements the action law
holds almost everywhere. The exceptional set may depend on the pair.

Indeed $s(x)$ has the law of Haar measure restricted to a fundamental
domain, with Haar measure normalized accordingly. The map
$g\mapsto(g\xi_0,g\eta_0)$ is a submersion onto the conull open set
of pairs differing in both coordinates. Thus the boundary identities
apply almost everywhere at $s(x)$ and also at $s(xp)$ for each fixed
$p$, since $xp$ has the same law as $x$ and the lattice elements in
the identities take only countably many values.
Put $J_x=J(s(x)\xi_0,s(x)\eta_0)$. For $p\in A_0$, \eqref{au:join}
gives
\[
                C(x,p)=J_x^{-1}C'(x,p)J_{xp}.
\]
Replacing $C'$ on all of $P'$ by the right side gives a right cocycle
whose lifted action agrees with the first on $A_0$.

\ass{Detecting the identity}
The resulting unitary representations on $L^2(Z\times\mathcal H)$ are
measurable and hence strongly continuous. Indeed averaging translates
of a vector against a compactly supported continuous function gives a
continuous vector by continuity of translation in $L^1$. These vectors
span a dense subspace, since a vector orthogonal to all of them is
orthogonal to almost every translate of each member of a countable
dense set.

A word $W$ in the two lifted actions whose projection to $G$ is the
identity acts by $(x,h)\mapsto(x,h\kappa_W(x))$. Write $U_W$ for its
operator and $v=\one_{Z\times\{1\}}$. Then
\[
        p(W):=\Pr\{\kappa_W(x)\ne1\}=1-\langle U_Wv,v\rangle .
\]
In particular $p(W)=0$ gives the identity transformation on every
label, since $\mathcal H$ is countable. Strong continuity gives
continuity of $p(W)$ in the parameters of any such word.
Conjugating $W$ by any lifted word leaves $p(W)$ unchanged, since
it conjugates the label after a measure-preserving change of base.

\ass{Commutation across the factors}
Consider an upper unipotent in one simple factor and a lower unipotent
in the other. Their lifted commutator $W$ projects to the identity.
Conjugate by lifts of diagonal elements contracting the first unipotent
and centralizing the second. The two actions agree on these diagonals,
so the conjugated words are the commutators of the corresponding
conjugated generators. Their probabilities $p$ tend to zero and all
equal $p(W)$. Thus the lifts commute. The remaining commutations
across the factors already hold in $P$ or $P'$.

Suppose $W$ uses only lifts in the first factor and projects to the
identity. By commutation the set $\{x:\kappa_W(x)\ne1\}$ is invariant
modulo null sets under the second factor, whose triangular subgroups
generate it. This factor acts ergodically on $Z$. Indeed the indicator
of an invariant set lifts to a function on $G$ depending almost
everywhere only on the first coordinate, by Fubini and right invariance
in the second. It is left invariant under the dense first projection
of $\G$, hence under the whole first factor by continuity of translations
in $L^1_{\mathrm{loc}}$. Thus it is constant almost everywhere.
Consequently $p(W)\in\{0,1\}$, and the same holds with the factors
interchanged.

\ass{Local multiplication and extension}
In either factor use the continuous Gauss decomposition near the
identity into lower unipotent, diagonal and upper unipotent. Denote
the product of their lifts by $L(a)$. For $a,b$ sufficiently close to
the identity the word
\[
                     L(a)L(b)L(ab)^{-1}
\]
projects to the identity and uses only this factor. Its probability
$p$ is continuous in $(a,b)$, takes values in $\{0,1\}$ and vanishes
at $(1,1)$. Thus $L(a)L(b)=L(ab)$ on a smaller neighborhood, as
transformations modulo null sets.

Subdivide a path from the identity into small increments and multiply
their lifts. The local multiplication law gives independence of fine
subdivision. Subdivide a homotopy relative to the endpoints into
rectangles so small that all side and diagonal increments belong to the
multiplication neighborhood. The two products across each rectangle
equal the lift of its diagonal. Thus the product depends only on the
homotopy class. Concatenating a path with a left translate of a second
one gives the multiplication law on the universal cover. The two
factor actions commute, giving an action of $\widetilde G$.
On the connected simply connected triangular groups the Gauss lifts
agree locally with the original actions, hence everywhere by subdivision.

The action admits a jointly measurable cocycle $\widetilde C(x,g)$.
Cover $\widetilde G$ by countably many translates of a small identity
chart. Fix a word of lifted transformations at each chart center.
On the first chart containing $g$ use that word followed by the Borel
Gauss formula for the local increment. This gives a representative
whose cocycle law holds almost everywhere in $x$ for each fixed pair
of increments.

\ass{A homomorphism of the lifted lattice}
Let $\widetilde\G$ be the inverse image of $\G$ in $\widetilde G$,
so $Z=\widetilde\G\backslash\widetilde G$. For $u,v\in\widetilde G$ put
\[
             W(u,v)=\widetilde C(\widetilde\G u,u^{-1}v).
\]
By Fubini the cocycle law holds for almost every initial point and
pair of increments. Lifting the initial point to $u$ and changing
increments to $u^{-1}v,v^{-1}w$ gives
$W(u,v)W(v,w)=W(u,w)$ for Haar-almost all triples.
Fixing a generic initial point $u_0$ and putting $\psi(u)=W(u_0,u)$
gives $W(u,v)=\psi(u)^{-1}\psi(v)$ almost everywhere.
Simultaneous left invariance under $\lambda\in\widetilde\G$ now gives
\[
      \psi(\lambda u)\psi(u)^{-1}=\psi(\lambda v)\psi(v)^{-1}
      \qquad\text{for almost all }u,v .
\]
The common value $\rho(\lambda)$ defines a homomorphism
$\rho:\widetilde\G\to\mathcal H$, since the identities
$\psi(\lambda u)=\rho(\lambda)\psi(u)$ hold simultaneously almost
everywhere for the countable lifted lattice.

For each \emph{fixed} $g\in\widetilde G$ we also need
\begin{equation}\label{au:fixedg}
 \widetilde C(\widetilde\G u,g)=\psi(u)^{-1}\psi(ug)
 \quad\text{for almost every }u .
\end{equation}
The graph $v=ug$ has measure zero in the pair space. Instead keep $v$
free and apply Fubini in $u$ and the second increment $(ug)^{-1}v$.
For almost every $(u,v)$ the cocycle identity gives
\[
 \widetilde C(\widetilde\G u,g)\,W(ug,v)=W(u,v).
\]
The formula for $W$ holds almost everywhere for both $(ug,v)$ and
$(u,v)$. Substitution and cancellation give \eqref{au:fixedg}.

\ass{Finiteness of the image}
Pass to the finite-index subgroup $\Delta=\rho^{-1}(D^k)$ and let
$\chi$ be any coordinate of $\rho|_\Delta$, viewed as a real character.
We first show that $\chi$ vanishes on the intersection of $\Delta$
with the covering kernel. The quotient $Z_0=\Delta\backslash\widetilde G$
is a finite cover of the compact space $Z$. Take Haar probability $dx$
on $Z_0$ and a Borel section $\tau$ with relatively compact image. Put
\[
 I(g)=\int_{Z_0}\chi\big(\tau(x)g\tau(xg)^{-1}\big)\,dx .
\]
For $g$ in a compact set the argument of $\chi$ ranges over a finite
subset of $\Delta$ by discreteness. The cocycle identity and invariance
of $dx$ make $I$ a locally bounded real homomorphism. It is continuous
by $I(g^m)=mI(g)$, hence zero since $\widetilde G$ is connected with
perfect Lie algebra. For $z\in\Delta$ in the covering kernel, centrality
gives $xz=x$ and $\tau(x)z\tau(xz)^{-1}=z$. Thus $\chi(z)=I(z)=0$.

The character therefore descends to the image of $\Delta$ in $\G$.
This image has finite index and still has dense projections by
connectedness of the factors. It is an irreducible lattice in a
connected semisimple group of real rank two with trivial center and
no compact factors. A nonzero real character would have a kernel of
infinite index containing the commutator subgroup of this lattice.
The latter has dense projections, since the closure of each projection
contains all commutators of the corresponding simple factor. In
particular the kernel would be infinite, contrary to the Margulis
normal subgroup theorem \cite[Theorem~17.1.1]{Morris}. Thus every
coordinate vanishes on $\Delta$, and $F=\rho(\widetilde\G)$ is finite.

\ass{Returning to the boundary}
The function $B(\widetilde\G u)=F\psi(u)$ is well defined almost
everywhere with values in $F\backslash\mathcal H$. By
\eqref{au:fixedg} applied to the lift of each $p\in P$ we have
$B(xp)=B(x)C(x,p)$ almost everywhere. On $G$ put
\[
         L(\lambda s(x))=B(x)c^-(\lambda,s(x)\xi_0)^{-1}
                  \qquad(\lambda\in\G).
\]
For $s(x)p=\gamma s(xp)$ the cocycle identity gives
$c^-(\lambda\gamma,s(xp)\xi_0)=c^-(\lambda,s(x)\xi_0)C(x,p)$.
Hence $L(gp)=L(g)$ almost everywhere for each fixed $p$.
In local product coordinates $g=t(\xi)r$ for $G\to G/P=\TT$,
Fubini gives $L(t(\xi)rp)=L(t(\xi)r)$ for almost every $(\xi,r,p)$.
Changing variables from $(r,p)$ to $(r,rp)$ shows that $L$ is
essentially constant on almost every fiber. Its measurable descent
satisfies $L(\gamma\xi)=L(\xi)c^-(\gamma,\xi)^{-1}$ by the cocycle
identity. Choose $b$ measurably with $L(\xi)=F b(\xi)$. Then
$F b(\gamma\xi)c^-(\gamma,\xi)=F b(\xi)$, as required.
\end{proof}

\section{The strip estimate for paths}\label{au:stripproof}
\begin{proof}[Proof of Lemma~\ref{au:strip}]
Fix states $q,r$ in the same strongly connected component.
Append a fixed path from $r$ to $q$ to each path from $q$ to $r$.
This operation is injective and changes the length and each displacement
by bounded amounts. The weight $m$ thus changes by a bounded factor.
Split the sum into the two strips $a\le D$ and $b\le D$.
Both projections are dense, so we may interchange the factors and
treat loops at $q$ with $b$ bounded. There $m(w)$ is comparable to $e^{-a(w)}$.

Let $\W$ be the set of \emph{all} loops at $q$, including the empty
loop. Suppose that for some $R$ and $c>0$ we have
\[
          \sum_{\substack{w\in\W,\ |w|\le N\\ b(w)\le R}}e^{-a(w)}\ge cN
\]
along a subsequence. In this proof $M\ge1$ bounds
the first displacement of a letter.
Use the disk model centered at $o_X$ with normalized angle $\sigma_X$.
For $s=e^{-1/N}$ form the following measure on $\overline X\times Y$
using \emph{all} loops
\[
 \mu_s=(1-s)\sum_{w\in\W}s^{|w|}e^{-a(w)}\,
        \delta_{w_Ao_X}\otimes e^{-2d_Y(z,w_Bo_Y)}\,dz ,
\]
where $dz$ is area. We need only local finiteness until we have
separated the images of the first returns.

\smallskip
\noindent\textit{A nonzero limit.}
For fixed $z$, put $a(w),d_Y(z,w_Bo_Y)$ in unit shells with integer
lower ends $j,k$. The number of loops in these shells with first
direction in an arc $I$ is $O((1+e^j|I|)e^k)$ by packing. Indeed
loop labels are distinct, orbit multiplicities are bounded, and a
fixed thickening widens $I$ by $O(e^{-j})$. In the innermost shell
we can allow all directions. Since $a(w)\le M|w|$, the weighted
sum at $z$ is bounded by a constant times
\[
 (1-s)\sum_{j,k\ge0}s^{j/M}(e^{-j}+|I|)e^{-k}
       \ll_M 1-s+|I|,
\]
uniformly in $z$. For bounded $j$ the contribution is $O(1-s)$.
Thus we have uniformly bounded mass over compact subsets of $Y$
and can pass to a vague limit. It is supported on $\partial X\times Y$,
and the arc bound gives a bounded density $f(\xi,z)$ with respect
to $d\sigma_X(\xi)\,dz$.

Write $B_t$ for the closed ball about $o_Y$ of radius $t$. Since
$s^N=e^{-1}$, the loops in the assumed strip sum give
\[
 \mu_s(\overline X\times B_1)\ge
     cN(1-s)e^{-1-2(R+1)}\operatorname{area}(B_1).
\]
The right side has positive limit. The compact-set inequality for
vague convergence therefore gives $f\ne0$.

For almost every $\xi$, $f(\xi,\cdot)$ is either positive almost
everywhere or zero almost everywhere. Indeed the kernels at $z,z'$ differ by
a factor at most $e^{2d_Y(z,z')}$. Tensor with area in the unused
variable, test against compactly supported nonnegative continuous
functions on $\overline X\times Y\times Y$ and pass to the limit. This gives
$f(\xi,z)\le e^{2d_Y(z,z')}f(\xi,z')$ for almost every triple.
Thus $\{f>0\}=E\times Y$ modulo null sets, with $\sigma_X(E)>0$.

\smallskip
\noindent\textit{First returns have disjoint images.}
Let $\mathcal F$ consist of the
nonempty loops with no intermediate visit to the chosen state. For a nonnegative function $h$ set
\[
                 Ph=\sum_{u\in\mathcal F} h\circ u^{-1},
           \qquad u(\xi,z)=(u_A\xi,u_Bz).
\]
We claim that $f\ge Pf$. For any finite set of first returns $u$,
prepend each $u$ to \emph{all} loops. The resulting families are
disjoint since the first return is recovered at the next visit to the
chosen state. The strip restriction was used only to obtain nonzero mass.

For a fixed $u$, the measure of its family is obtained by multiplying
each term for $w$ by the factor
\[
 s^{|u|}e^{a(w)-a(uw)}
     =s^{|u|}\exp\big(d_X(o_X,x)-d_X(o_X,u_Ax)\big),
     \qquad x=w_Ao_X,
\]
and then pushing forward by $u$. The second kernel is translated exactly, since $u_B$ is an isometry.
The exponential extends continuously to the forward derivative
$|u_A'(\xi)|$ by the disk formula. As $s\to1$ this derivative
cancels the angular Jacobian of the pushforward, so the family
has limiting density $f\circ u^{-1}$. Sum over the finite set and
then exhaust $\mathcal F$ to obtain the claim.

Put $D=f^2-P(f^2)\ge0$ since $f^2\ge(Pf)^2\ge P(f^2)$. Telescoping gives
\[
 \sum_{m=0}^j P^mD=f^2-P^{j+1}(f^2)\le f^2.
\]
By unique first-return factorization, including the empty loop,
$\sum_{w\in\W}D\circ w^{-1}=\sum_{m\ge0}P^mD\le f^2$.
For $b(w)\le R$ we have $w_B B_t\subset B_{t+R}$ and
$|w_A'|\ge e^{-a(w)}$. Integrate over $\partial X\times B_{t+R}$
and change variables in each term. Every finite family $E_0$ of
loops in the strip therefore satisfies
\[
 \int_{\partial X\times B_{t+R}} f^2
 \ \ge\ \Big(\sum_{w\in E_0}e^{-a(w)}\Big)
               \int_{\partial X\times B_t}D .
\]
The left side is finite by local boundedness. The strip sum diverges,
so $D=0$ almost everywhere since $t$ is arbitrary.

Equality in $f^2\ge(Pf)^2\ge P(f^2)$ implies that at most one summand
is positive and $f=Pf$. Thus the $u_AE$ are disjoint modulo null sets
and lie in $E$. Iteration gives almost everywhere
\begin{equation}\label{au:eq}
             f(w_A\xi,w_Bz)=f(\xi,z)\qquad(\xi\in E,\ w\in\W).
\end{equation}
For distinct loops of the same letter length neither can be a proper
prefix of the other. After their common initial returns they split at
different first returns, so their images of $E$ are disjoint modulo
null sets. Consequently
\[
 \sigma_X(E)\ge\sum_{w\in\W,\ |w|=n}\sigma_X(w_A E)
        \ge \sigma_X(E)\sum_{w\in\W,\ |w|=n}e^{-a(w)}.
\]
Since $\sigma_X(E)>0$, the sum of the weights at each length
is at most one. This gives a uniform bound on the total mass of
$\mu_s$, as the second kernel has constant finite integral and
$(1-s)\sum_{n\ge0}s^n=1$. Hence $f$ is integrable.

\smallskip
\noindent\textit{The density is independent of angle on $E$.}
Put $F(\xi)=f(\xi,\cdot)\in L^1(Y)$. Take arcs of radius $e^{-a(w)}$
about the directions of $w_Ao_X$ for $b(w)\le R$ and $a(w)\ge1$.
They have bounded overlap in each unit $a$-shell by packing.
Their lengths up to $a\le MN$ sum to $\gg N$ along our subsequence.
Thus infinitely many shells have arc union of measure at least some
$\kappa>0$. Every tail union has measure at least $\kappa$, so their
limsup has positive measure.

Take a point of approximate continuity $\theta$ of $F$ in this limsup.
Such points have full measure by the density theorem applied to inverse
images of a countable base of $L^1(Y)$. We need not assume $\theta\in E$.
Take corresponding loops $w$ with $a(w)\to\infty$. Outside an arc of radius $\delta$ about the
direction of $w_A^{-1}o_X$, the map $w_A$ sends the circle within
$C_\delta e^{-a(w)}$ of $\theta$. Indeed up to rotations it multiplies
the tangent of the half-angle by $e^{-a(w)}$. For any $\epsilon>0$ the set
in that target arc where $\|F-F(\theta)\|_1>\epsilon$ has length
$o(e^{-a(w)})$. Its preimage has length $o(1)$ since
$|(w_A^{-1})'|\le e^{a(w)}$. Letting $\delta\to0$ gives $F(w_A\xi)\to F(\theta)$ in measure.
But by \eqref{au:eq}, for almost every $\xi,\xi'\in E$,
\[
 \|F(w_A\xi)-F(w_A\xi')\|_1=\|F(\xi)-F(\xi')\|_1.
\]
The left side tends to zero in measure on $E^2$, whereas the right
side is independent of $w$. Hence $F$ is essentially constant on $E$.

The common value is nonzero since $f\ne0$ and $f$ vanishes off
$E\times Y$. By \eqref{au:eq} it gives a finite measure on $Y$
invariant under every $w_B$, hence also under the group they generate.
A disk carrying more than half the mass meets all its translates,
so its center has bounded orbit. The group fixes the circumcenter
of this orbit and thus lies in an abelian group of rotations.

The projection of $\G$ to $B$ is injective. Indeed its kernel
is a closed discrete subgroup of $A$ normalized by a dense subgroup,
hence normal in $A$. Each conjugacy orbit in it is connected, so the
kernel is central and therefore trivial.

Two distinct first returns $u,v$ would now commute. But the loops
$uv$ and $vu$ have different first returns, contradicting uniqueness
of the path with that label. With no first return only the empty
loop remains. With a single first return $u$ the loops are the
distinct powers of $u$. Since $b(u^k)$ is bounded, properness gives
$a(u^k)\to\infty$. The averages of $e^{-a(u^k)}$ tend to
zero, so the sum up to $k\le N/|u|$ is $o(N)$. This is again a
contradiction.
\end{proof}

\ifcombined
\clearpage
\markboth{\paperauthor}{References}
\phantomsection\label{allrefs}\pdfbookmark[0]{References}{bookrefs}
\noindent{\Large\bfseries\color{deep}References}\par
\else
\chaprefs{au:refs}

\fi
\fi
\end{document}